\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[letterpaper,textwidth=5.55in,textheight=8.25in,centering,headheight=16pt,headsep=17pt]{geometry}
\usepackage{microtype,xcolor}
\definecolor{lake}{RGB}{13,74,90}
\usepackage[colorlinks=true,linkcolor=lake,citecolor=lake,urlcolor=lake,pdfauthor={David Ganz},pdftitle={Universal optimal rate sets by changing one receiver price},pdfsubject={Vector-linear index coding and convex geometry}]{hyperref}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\conv}{conv}

\DeclareMathOperator{\argmax}{arg\,max}
\DeclareMathOperator{\diag}{diag}
\newcommand{\R}{\mathbb R}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cB}{\mathcal B}
\newcommand{\cF}{\mathcal F}

\newcommand{\dd}{\operatorname{dist}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\title{\color{lake}\bfseries Universal optimal rate sets by changing one receiver price}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Fix a dimension and an odd girth. We construct one undirected index coding instance in which changing a single positive rational receiver price realizes every nonempty effectively closed convex subset of the unit cube in that dimension as the entire maximizing face, up to rational affine isomorphism. The optimization is over the closed vector-linear rate region. All fields of characteristic different from two use the same graph, prices and identifications. The unknown-pair graph has maximum degree three. All prices can lie arbitrarily close to one.

The construction uses the ranks of two projections on triangular arrays of shift chains. A linear defect estimate is uniform over infinitely many supporting lines. We give a second realization on a flag of subspace terms over all fields. Applications include rational price intervals with no finite optimizer and a fixed-price comparison of abstract optimal face orders encoding truth in full second-order arithmetic.
\end{abstract}
\tableofcontents

\section{The problem and the results}

Suppose a sender has fixed the side information and can change the price paid for just one receiver's rate. At one price the optimal allocation is unique. At another there may be a segment of equally good allocations. How different can the maximizing sets be if one keeps the instance and all other prices fixed?

For a fixed broadcast length there are only finitely many message-length vectors. Even the convex hull of all the resulting rates has only finitely many faces. We allow unbounded lengths and take the closure. The resulting geometry includes, in a single instance, every convex set in a broad effective class. The correspondence remembers the entire vector of rates.

\subsection{Coding convention}

Let $G$ be a finite simple undirected graph with vertex set $V$. A vertex $v$ demands the vector $x_v\in k^{m_v}$ and knows $x_u$ for every neighbor $u$ in $G$. The other messages are arbitrary and independent. A single linear map of all messages to $k^c$, with $c>0$, is broadcast. Each receiver must recover its own input without error. Zero lengths are allowed. We write $H=\overline G$ for the graph of unknown pairs. Sparse degree restrictions below refer to $H$.

Write
\[
 \cB_k(G)=\overline{\{(m_v/c)_{v\in V}:
                     \text{a linear code exists over }k\}}.
\]
Every coordinate is in $[0,1]$, since the encoder must be injective on each individual input. Independent repetitions and direct sums give convexity after closure. For prices $w\in\R^V$ write
\[
 \cF_k(G,w)=\argmax_{r\in\cB_k(G)}\langle w,r\rangle .
\]
Maximizers exist by compactness. We call an optimizer finite if its rate vector is realized by an actual code of some finite broadcast length.

A negative index for a subset $P$ of a cube is a program enumerating rational open boxes whose union relative to the cube is its complement. Such sets are called co-c.e.\ closed or effectively closed. The input need not supply inner approximations, a modulus for a Hausdorff limit, or a point of the set. We take program numbers $m\ge2$ by a fixed shift of an ordinary enumeration.

\begin{main}\label{main:graph}
Fix $d\ge1$, an odd $g=2l+1\ge3$ and rational $\epsilon>0$. There exist a finite $G$, distinct receivers $v_x,v_y,v_1,\ldots,v_d$, and prices $w(p)$, rational affine in $p$, with these properties.
\begin{enumerate}
\item $H$ has maximum degree three, girth $g$ and a homomorphism to the cycle of length $g$. At equal message lengths the optimal broadcast length per input symbol is $g/l$, attained over every field.
\item For $0\le p\le2$ the prices lie in $[1,1+\epsilon]$. Exactly one coefficient, that of $v_x$, changes, and it increases strictly.
\item Let $m$ be a negative index for a nonempty convex $P_m\subseteq[0,1]^d$. For every
\[
                 \frac2m<p<\frac2{m-1}
\]
there is the same rational affine isomorphism from $P_m$ onto $\cF_k(G,w(p))$ for all fields $k$ of characteristic different from two. The inverse reads just $v_1,\ldots,v_d$ and multiplies by a known positive rational number depending on $m$.
\end{enumerate}
The price rule and both affine maps are effective for the fixed instance. All auxiliary rates are uniquely specified.
\end{main}

In particular one may choose a rational midpoint for every index. There is no uniform positive lower bound on the lengths of these price intervals. Their endpoints tend to zero in the parameter $p$. The physical price tends to a positive constant.

\subsection{A second host}

A subspace term is formed using only sum and intersection starting with finitely many subspace variables. A flag is a list of terms nested on every assignment of finite-dimensional subspaces of a common space. Its dimension cone is the closed conic hull of the attainable lists of dimensions. We normalize its last coordinate to one. The normalization is compact since all other coordinates lie between zero and the last.

\begin{main}\label{main:flag}
For each $d\ge1$ there is a flag of $d+4$ terms on five variables and two fixed rational linear forms $f,h$. On its normalized dimension cone the maximizing face of $f+ph$ is rationally affinely isomorphic to $P_m$ on the same intervals as in Theorem~\ref{main:graph}, for every nonempty convex input. This works over every field, including characteristic two. Both affine maps are effective for the fixed flag.
\end{main}

The second theorem does not prescribe the lengths of the expressions. Substitutions will keep the number of variables small while making the terms much longer. As in the first theorem the objective is imposed directly on the entire normalized set.

\subsection{Geometry detectable at rational prices}

We use the abstract face order, including the empty face and the whole body. Isomorphisms preserve inclusion in both directions. There is no topological or affine requirement on such isomorphisms.

\begin{main}\label{main:logic}
In Theorems~\ref{main:graph} and~\ref{main:flag} one may take $d=4$ and fix a rational reference price. There is a computable map from sentences of full second-order arithmetic to rational prices such that the optimal face has face order isomorphic to that at the reference price exactly for the true sentences. On these inputs every nonempty proper face of the optimizing body is an exposed point or an exposed segment.
\end{main}

Here second-order arithmetic uses the standard natural numbers and \emph{all} their subsets. The construction of a price uses only syntax. The comparison is made between faces in the same fixed instance. We give the geometric coding in full in the last part of the paper.

\subsection{A distinction about projections}

Suppose a linear map sends a face onto a desired convex set. An inverse image of a single point can already be a high-dimensional body. If an objective on the image is pulled back, the fiber over every maximizing point survives. Thus the dimension of the new face, its number of extreme points and its abstract face order can all depend on variables that the projection forgot.

A separate issue arises even for an affine copy. Let a compact convex set in the plane be the convex hull of the closed unit disk and $(1,1)$. Its intersection with the line $y=1$ is an exposed segment. The endpoint $(0,1)$ is exposed relative to the segment, but the disk has only one supporting line there. That line contains the entire segment. No finite multiple of the first objective added to the second exposes the endpoint on the original body.

These two issues require different arguments. We will assign the ranks of auxiliary events so that an arrangement has no freedom left in its observed coordinates. We will then bound the possible improvement of a competing price objective by a constant times the loss in the first objective. A common constant for infinitely many prices is essential.

\section{Background and proof structure}

\subsection{Index coding and ranks}

The graph formulation of index coding and the role of matrix rank in scalar linear coding go back to the work of Bar-Yossef, Birk, Jayram and Kol~\cite{BY}. The distinction between single rates and regions is important in the general capacity problem~\cite{ABK}. We restrict the encoding map to be linear throughout. The vector formulation brings in large arrangements of subspaces, as in the connections between linear network coding, index coding and discrete polymatroids studied by Muralidharan and Rajan~\cite{MR}. See also El Rouayheb, Sprintson and Georghiades~\cite{ESG} for reductions among network coding, index coding and matroid representation.

There are two natural rank conventions for a graph. One can assign equal-sized blocks to every vertex and optimize the ambient dimension. One can instead fix an ambient dimension and observe the block ranks separately. Fractional Haemers bounds use the first convention~\cite{BC}. Our use of mutually annihilating idempotents is related to the second. We derive the exact decoder statement below, since the complement convention and the availability of nonsymmetric idempotents matter for it.

Undecidability in information theory provides another reason to distinguish between actual finite objects and their limit regions. Examples include the conditional independence problem of Li~\cite{Li} and the undecidability of network coding studied by Li~\cite{LiNet}. For index coding, related questions concern which lengths attain a given rate and how those lengths vary with characteristic~\cite{GanzIndex,GanzPrime}. K\"uhne and Yashfe~\cite{KY} prove undecidability for multilinear matroid representation, a finite-dimensional existence question. Here we prescribe the entire set of optimal normalized rates in the closure. Attainability of an individual finite vector is a separate problem.

\subsection{The external realization input}

Let $L$ be a finite label set. For a family of subspaces $U_i$ over $k$, set
\[
 H_U(S)=\dim\sum_{i\in S} U_i,\qquad S\subseteq L.
\]
Write $\mathcal R_k(L)$ for the closed cone generated by these vectors. Functional dependence is an equality
\[
 H_U(A\cup B)=H_U(A),
\]
and marginal independence for two labels is equality of the dimension of their sum with the sum of their dimensions. These are homogeneous linear equations. The distinction between a cone of dimensions and a cone of entropies is substantive in the theory of rank inequalities~\cite{Ingleton,DFZ}. We use only the following linear-rank assertion.

\begin{theorem}[Chen {\cite[Corollary 8]{Chen}}]\label{th:chen}
For a nonempty convex co-c.e.\ closed $K\subseteq[0,1]^a$ one can effectively choose $L$, distinguished labels $Y_1,\ldots,Y_a$, an integer $C_*\ge2$ and finitely many functional dependencies and marginal independences $\Sigma$ so that
\[
 \{(h(Y_i))_{i=1}^a:h\in\mathcal R_k(L),\
 h(L)=1,\ h\models\Sigma\}=C_*^{-1}K
\]
over every field $k$. Singleton braces are suppressed in $h(Y_i)$.
\end{theorem}

This is the only external universality theorem used in the proof. We use the same labels and equations over all fields. Chen also explains why general constrained objectives need not admit a finite penalty~\cite[Section 6.1]{Chen}. Universal sections and positivity tests in linear rank cones occur in~\cite{GanzCone}. Our arguments below treat the extra coordinates in a coding problem explicitly. In particular, the closed rank cone in Theorem~\ref{th:chen} is used \emph{before} its equations are imposed. We never require a sequence of finite arrangements that satisfies the equations exactly.

\begin{lemma}\label{lem:normalize}
Every $h\in\mathcal R_k(L)$ with $h(L)=1$ is a limit of individual normalized dimension vectors $H_U/H_U(L)$. Their total dimensions can be taken divisible by any given positive integer.
\end{lemma}
\begin{proof}
Approximate in the conic hull by finite combinations with nonnegative rational coefficients. Total rank tends to one, hence is eventually positive. Clearing denominators multiplies all coordinates by the same integer. Take the direct sum of the indicated numbers of copies label by label. Normalize and repeat each arrangement as needed to ensure divisibility. All limits are unchanged.
\end{proof}

\subsection{Plan of proof}

A finite system of endomorphisms gives an infinite sequence of supporting inequalities with a uniform rank error. Its explicit models are triangular arrays of nilpotent shifts. A single convex set records all negative indices. Its first two coordinates are linked to two ranks in the endomorphism system. The other coordinates store the point of the selected set.

We realize this combination by partitions of idempotents, and then by a graph with sparse unknown pairs. Rate comparisons remove all unwanted coordinate variation. The estimates in the reverse direction are linear in the loss in the sum of the rates. An independent subspace construction implements the same system by a short flag.

The identities that remove conjugations come from Slofstra's constructions for solution groups~\cite[Section 4]{Slofstra}. We give their matrix forms and count the extra dimensions they expose. The arguments use the rank metric on matrix algebras. Related questions about repairing matrices in this metric are studied in~\cite{GanzRepair}. A repair of the whole system to an exact solution would be much stronger than anything we need.

\section{Calculus of small rank errors}\label{sec:errors}

We collect the estimates used in both directions of the construction. They concern actual finite vector spaces. The field is arbitrary unless we explicitly divide by two.

For two rectangular maps of the same shape let
\[
                  d(A,B)=\rk(A-B).
\]
Fix an error scale $\delta\ge0$ in dimension units. We write $A\simeq B$ when $d(A,B)\le C\delta$ for a constant depending only on the fixed finite presentation under discussion. For numbers we use absolute difference instead of rank. No constant in this convention depends on a field or on an ambient dimension. Dependence on the exponent of a power will be displayed explicitly whenever the exponent can vary.

For a sequence of models in dimensions $D_j$, we will also use these estimates when the maximum of finitely many residual ranks and numerical errors is $o(D_j)$. In that case take this maximum for $\delta$. One may include $1$ in the maximum for the purpose of rounding along a sequence tending to infinite dimension. For a reverse estimate from a code with prescribed deficit we never include $1$. Thus all reverse estimates remain exact at zero loss.

\begin{lemma}\label{lem:calc}
The following rules hold for maps of compatible sizes.
\begin{enumerate}
\item The distance of two sums is bounded by the sum of the distances. The same bound holds for two products with corresponding factors. In particular
\[
 |\rk A-\rk B|\le d(A,B).
\]
\item A fixed block array of errors of size $O(\delta)$ has rank $O(\delta)$. Restriction, compression and multiplication on either side by any maps cannot increase the rank of one error.
\item If $\rk(P^2-P)\le\eta$, there is an idempotent $P_0$ with $d(P,P_0)\le\eta$. If $P$ acts in a given corner, the replacement can be made in that corner.
\end{enumerate}
\end{lemma}
\begin{proof}
Use the decomposition $AB-CD=(A-C)B+C(B-D)$ and induction. For a block array sum the maps supported in single blocks. Finally $\ker(P^2-P)$ is invariant under $P$, and on that kernel the restriction is idempotent. Keep the restriction and extend by zero on any complement. The difference vanishes on a subspace of codimension at most $\eta$. The same proof within the image of an idempotent gives the corner version.
\end{proof}

One can equivalently use the algebra of sequences of matrices modulo the ideal of sequences whose ranks are bounded by a fixed multiple of the prescribed error. We will use the elementary rules above so that an additional limit argument is unnecessary. In particular, algebraic deductions by a fixed finite number of additions and multiplications give linear bounds. Taking the rank of a sum requires more care.

\begin{lemma}[Partitions]\label{lem:partition}
Suppose $P_i^2\simeq P_i$ for $1\le i\le s$, and $P_iP_j\simeq0$ for all $i\ne j$. For fixed $s$,
\[
       \rk\Big(\sum_i P_i\Big)=\sum_i\rk P_i+O(\delta).
\]
If the sum of the ranks is within $O(\delta)$ of the ambient dimension, then $\sum_i P_i\simeq I$.
\end{lemma}
\begin{proof}
Write $A$ for the block row of these maps and $B$ for the block column. Then $BA\simeq\diag(P_i)$ and
\[
 AB\simeq\sum_i P_i,\qquad
 B(AB)A=(BA)^2\simeq\diag(P_i).
\]
The second identity gives a lower bound for $\rk(AB)$, and subadditivity gives the matching upper bound for the sum. This sum is approximately idempotent. Repair it using Lemma~\ref{lem:calc}. The rank of the complement of an exact idempotent is its corank, proving the last assertion.
\end{proof}

\begin{lemma}[Containment and equivalence]\label{lem:contain}
For approximate idempotents write $P\preceq Q$ if $PQ\simeq QP\simeq P$. Then
\[
 \rk P\le\rk Q+O(\delta).
\]
If the ranks agree within $O(\delta)$, then $P\simeq Q$. If $A\simeq QAP$, $B\simeq PBQ$, $BA\simeq P$ and $AB\simeq Q$, then the ranks of $P,Q$ agree within $O(\delta)$, even on spaces of different dimensions.
\end{lemma}
\begin{proof}
The first inequality follows from $QP\simeq P$. The approximate idempotents $P,Q-P$ annihilate one another in both orders, so their ranks add to the rank of $Q$ up to $O(\delta)$. For the last assertion, bound the rank of $BA$ by that of $Q$ up to the support errors, and use $AB$ for the opposite inequality.
\end{proof}

\begin{lemma}[Trimming conflicts]\label{lem:trim}
Let $H$ be a fixed finite simple graph. At its vertices let $P_i$ be approximate idempotents such that $P_iP_j\simeq0$ in each direction on edges. There are exact idempotents $J_i\simeq P_i$ with $J_iJ_j=0$ on every directed edge.
\end{lemma}
\begin{proof}
First repair the individual idempotents, writing $Q_i$ for the results. Each product on an edge still has rank $O(\delta)$. Inside $\im Q_i$ keep the subspace
\[
           U_i=\im Q_i\cap\bigcap_{j\sim i}\ker Q_j .
\]
Its codimension in $\im Q_i$ is at most $\sum_{j\sim i}\rk(Q_jQ_i)$. Follow $Q_i$ by a projection from its image onto $U_i$. The resulting $J_i$ fixes $U_i$, has kernel containing $\ker Q_i$, and differs from $Q_i$ by rank at most the discarded dimension. The choices at adjacent vertices work simultaneously because $U_j$ lies in $\ker Q_i$.
\end{proof}

Notice that the trimming lemma does not keep partition sums exact. We will apply it at the end, after converting every required equation into a graph constraint together with an objective bound. Loss in a partition sum is then allowed on an approximating sequence of codes.

\section{Triangular chains and a uniform family of prices}

Let $W$ have dimension $D>0$. Take endomorphisms $E,Y,T,U,V,R,B$ of $W$. Require $E,Y$ to be idempotents. Impose
\begin{align}
 TE&=ET,& TU&=UT,\label{eq:comm}\\
 U&=U(I-E),& VU&=I-E,\label{eq:source}\\
 U&=TR,& T&=UVT,\label{eq:image}\\
 E-Y&=BTE,& EY=YE&=Y,\qquad TY=0.\label{eq:kernel}
\end{align}
Products act from right to left. In an exact solution the map $U$ takes the complementary block of $E$ isomorphically onto $\im T$ and intertwines the corresponding restrictions of $T$. The second output $Y$ detects the kernel on the $E$ block. Put
\[
 X=\rk E,\qquad Z=\rk Y,\qquad
 L_n(X,Z)=\frac{2X}{n-1}-Z,\quad c_n=\frac{2}{n(n-1)}
\]
for $n\ge2$.

\begin{theorem}[Uniform bound]\label{th:chain}
If all residuals, including idempotence residuals, have rank at most $\eta$, then for all $n\ge2$
\[
                  L_n(X,Z)\le c_nD+C\eta
\]
with an absolute constant $C$. The same conclusion holds if the first equation of \eqref{eq:kernel} is replaced by
\[
                     X-\rk(TE)\le Z+\eta.
\]
\end{theorem}
\begin{proof}
We use $\delta=\eta$. In the equation version, subadditivity gives the numerical alternative up to error $\eta$. Repair the idempotents first. For the repaired $E$ replace $T$ by
\[
             ETE+(I-E)T(I-E).
\]
Each discarded block has rank at most the rank of the commutator, hence $O(\eta)$. All equations and the numerical inequality retain accuracy $O(\eta)$. The changes in $X,Z$ cost at most $O(\eta)$ uniformly since $2/(n-1)\le2$. Use the same letters for the replacements. Now the splitting by $E$ is exactly preserved by $T$.

Write $r_i=\rk T^i$, so that $r_0=D$. For $i\ge0$, the two equations of \eqref{eq:image} give
\[
 |\rk(T^iU)-r_{i+1}|=O(\eta).
\]
Indeed $T^iU\simeq T^{i+1}R$ gives the upper bound, and $T^{i+1}\simeq T^iUVT$ gives the lower. The errors are independent of $i$ since the factor $T^i$ multiplies an existing residual. On commuting $U$ through the power we pay a different cost,
\[
 T^iU-UT^i=\sum_{j=0}^{i-1}T^j(TU-UT)T^{i-1-j}.
\]
This costs $O(i\eta)$. The equations of \eqref{eq:source} imply
\[
 \rk(UT^i)=\rk((I-E)T^i)+O(\eta)
\]
by factoring through the right-hand map and then using $V$ in the other direction. Exact block diagonality now gives
\[
        r_i-r_{i+1}=\rk(T^i E)+O((i+1)\eta).
\]
The dimension lost in one step on any subspace of $\im E$ is at most the dimension of $\ker T\cap\im E$. By the numerical inequality this is at most $Z+O(\eta)$. Hence
\[
             \rk(T^i E)\ge X-iZ-O(i\eta).
\]
Sum for $0\le i<n$ and use $r_0-r_n\le D$. This yields
\[
                 nX-\binom n2 Z\le D+O(n^2\eta).
\]
Division by $\binom n2$ proves the bound. In particular the constant does not accumulate with the label $n$ of the supporting line.
\end{proof}

\subsection{Exact models at consecutive intersections}

For an integer $m\ge2$ take a basis
\[
          e_{j,t},\qquad 1\le j\le m,\quad 1\le t\le j .
\]
On chain $j$ let $T$ increase $t$ by one, killing $e_{j,j}$. Let $E$ be the coordinate projection onto chain $m$, and $Y$ the coordinate projection onto $e_{m,m}$. Set
\[
 Ue_{j,t}=
 \begin{cases}
 e_{j+1,t+1}&j<m,\\
 0&j=m .
 \end{cases}
\]
The image consists of all positions except the initial positions, hence equals $\im T$. At the final position of any chain both $TU$ and $UT$ vanish, and on the others they agree by the formula. Let $V$ be the inverse on the specified image with zero elsewhere. To obtain $R$, replace $t+1$ by $t$ in the nonzero branch of the formula for $U$. Let $B$ decrease $t$ by one on the longest chain and vanish on its first position and all other chains. These formulas give every identity \eqref{eq:comm}--\eqref{eq:kernel}.

The ambient dimension is $m(m+1)/2$ and the ranks of $E,Y$ are $m,1$. Denote the normalized outputs by
\[
             x_m=\frac2{m+1},\qquad y_m=\frac2{m(m+1)}.
\]
Both $L_m(x_m,y_m)=c_m$ and $L_{m+1}(x_m,y_m)=c_{m+1}$ hold. These are distinct supporting lines intersecting in precisely this point.

\begin{corollary}\label{cor:price}
Put $I_m=(2/m,2/(m-1))$ and $s_m(p)=p x_m-y_m$. For $p\in I_m$ every approximate model satisfies
\[
                    pX-Z\le D s_m(p)+C\eta .
\]
Among normalized limiting pairs satisfying the inequalities with zero error, equality is possible only at $(x_m,y_m)$.
\end{corollary}
\begin{proof}
Write $p$ as the strictly weighted average of the slopes $2/(m-1)$ and $2/m$. Take the same combination of the two inequalities, using that their $Z$ coefficients are both $-1$. Equality requires both individual slacks to vanish.
\end{proof}

\begin{example}
For $m=3$ the ranks are $(3,1)$ in dimension six. The adjacent inequalities are $x-y\le1/3$ and $2x/3-y\le1/6$. The midpoint price $5/6$ selects $(1/2,1/6)$ and the normalized objective is $1/4$. This exposes the same pair throughout $(2/3,1)$. The identities apply in characteristic three just as over the reals. Fractions in the inequalities are real coefficients of dimensions.
\end{example}

\subsection{How much of the chain structure is forced?}

The rank bound also records structural information in exact models. This provides a check on which quantities a realization can prescribe independently.

\begin{proposition}\label{prop:rigidchain}
In an exact solution with equality at an interior price in $I_m$, the nilpotent operator $T$ has equally many chains of every length from $1$ through $m$ and no other chains. Its restriction to $\im E$ has precisely the chains of length $m$ with that multiplicity.
\end{proposition}
\begin{proof}
In the proof of Theorem~\ref{th:chain}, equality at $n=m$ forces $r_m=0$ and equality at every step in the sum. With $q=Z$ the pair gives $X=mq$, $D=\binom{m+1}2q$. Thus
\[
             r_i-r_{i+1}=(m-i)q\quad(0\le i<m).
\]
The difference counts the chains of length at least $i+1$ for a nilpotent operator, as is seen on each Jordan block. Its successive differences give the asserted multiplicities over any field. The ranks of the powers on $\im E$ equal the displayed differences, giving exactly $q$ chains of length $m$ there.
\end{proof}

For the graph construction we only use the two coordinates of the pair. The multiplicities themselves would be unsuitable as visible parameters. For example they depend on whether one models a given rate by a code or by a large direct sum of the same code.

\section{Combining all inputs into one closed convex set}

Enumerate all programs for rational open boxes in the $d$-cube. Nonterminating programs with no output are permitted. Ignore malformed outputs. The survivors $P_m$ may be empty or nonconvex. Use the coordinates $(x,y,z)\in[0,1]^{d+2}$ and define
\begin{align*}
 A_m&=\{(x_m,y_m,x_m u):u\in P_m\},\\
 A&=\{0\}\cup\bigcup_{m\ge2} A_m,\qquad K=\conv A .
\end{align*}
Including zero makes $K$ nonempty even without any promise on the programs. The same scale $x_m$ shrinks all data coordinates on approaching the origin.

\begin{lemma}\label{lem:effective}
The set $K$ is compact and co-c.e.\ closed. For $p\in I_m$ the functional $p x-y$ is at most $s_m(p)$ on $K$. Its equality set is $\conv A_m$, with the convention that the convex hull of the empty set is empty.
\end{lemma}
\begin{proof}
A sequence of generators with index tending to infinity converges to zero. Bounded indices give only finitely many compact pieces. Compactness of the convex hull follows by Carath\'eodory's theorem~\cite{Rock}. For clarity, in dimension $D$ a convex combination of more than $D+1$ points can be reduced by an affine dependence. Subtract a multiple of that dependence from the coefficients until some coefficient first vanishes. Repetition proves the stated bound and compactness follows by taking the image of a finite compact product.

At stage $s\ge2$ use for $m\le s$ the surviving points after $s$ steps, transformed as above. Add the entire cube $[0,x_{s+1}]^{d+2}$. These are decreasing finite unions of compact rational polytopes. Indeed the next component lies inside the preceding tail cube. Complements of finite unions of open boxes in the closed cube are finite unions of closed boxes, allowing singletons on boundary hyperplanes. Their use does not entail a test for eventual emptiness.

The intersection of these generator approximations is exactly $A$. For a nonzero point only finitely many component indices can matter, and the decreasing outer approximations recover their true surviving sets. The convex hulls also decrease to $K$. Given a point common to all hulls, pass to a convergent subsequence of the at most $d+3$ coefficients and points used at each stage. Each limiting generator lies in every fixed earlier approximation. This gives a representation in $K$. Complements of rational polytopes are effectively open, proving the negative description.

Every generating pair satisfies the inequalities of Theorem~\ref{th:chain}. The origin has strict loss since $s_m(p)>0$. Other indices miss the unique intersection of the adjacent lines. A finite convex combination reaches equality just when all positive-weight terms reach equality. This proves the slice assertion.
\end{proof}

\subsection{Two independent systems with linked ranks}

Apply Theorem~\ref{th:chen} once to $K$. Denote its coordinates in order by $z_1,\ldots,z_{d+2}$ in this paragraph, so $z_1=x$ and $z_2=y$. Require output subspaces or idempotents with ranks
\[
                     z_i D=C_*H_U(\{Y_i\}),
\]
where $D$ is total dimension. Also place the system \eqref{eq:comm}--\eqref{eq:kernel} on a space of dimension $D$ and link the first two output ranks to $X,Z$. In a limiting construction these are numerical equalities up to $o(D)$.

\begin{lemma}\label{lem:links}
For each $u\in P_m$ the point $(x_m,y_m,x_m u)$ has approximating arrangements and triangular chains of the same dimensions satisfying all these links to vanishing relative error. The chain equations hold exactly. Conversely, any limit of normalized outputs of arrangements with vanishing relative errors in the rank constraints and output equations belongs to $K$.
\end{lemma}
\begin{proof}
Use the normalized vector supplied by Theorem~\ref{th:chen} and Lemma~\ref{lem:normalize} with divisor $\binom{m+1}2$. Choose dimensions tending to infinity. In those dimensions take repeated triangular chains. Round the desired output dimensions to nearest integers in $[0,D]$. Their relative errors tend to zero. In the converse direction pass to a subsequence of the finitely many normalized ranks in $[0,1]$. The limiting total rank is one and the limiting equations hold. Apply Theorem~\ref{th:chen}.
\end{proof}

\subsection{Why the link is only numerical}

A realization of the rank constraints may leave the positions of the subspaces essentially undetermined. Demanding that one of them coincide with the kernel of a chosen shift would couple this unknown geometry to a specific triangular model. The two systems use the same dimension but communicate only by numerical comparisons. In the graph proof these comparisons use maps between ranges. In the flag proof they use fresh copies in independent coordinate positions.

It is also important that the numerical comparison uses feasible points at the designated price. If $P_m$ is empty we still have the upper bound but cannot assert attainment of its right side. We return to that distinction when discussing optimal values.

\section{Rank constraints inside one matrix corner}\label{sec:corner}

We now prove the graph assertion. Throughout the graph construction $2$ is invertible in the field. An involution is a matrix with square $I$. A sign variable stands for an involution, and its positive and negative events are the idempotents $(I+x)/2,(I-x)/2$. Conversely an idempotent $P$ defines the sign $2P-I$. There is no inner product in this definition.

A word in signs has a reversal, written $w^*$, obtained by reversing the order of the letters and fixing each sign. Extend reversal linearly, with transpose of indices for rectangular arrays. We will impose finite systems of polynomial equations over $\Z[1/2]$ in signs, together with their reversals. In a forward model built from symmetric operators, reversal acts like an adjoint. In the reverse direction it is a formal operation only. The two-sided conflict used later is the reason for adjoining both equations.

\subsection{The four equal blocks}

Use a partition of identity into four idempotents. Require involutions conjugating the first idempotent $e$ to each of the other three. A partition here means both ordered products of unequal parts vanish and the parts sum to the specified identity. All these relations are polynomial in signs. The four parts necessarily have the same rank. In an approximate model in dimension $D_0$ their ranks are $D_0/4+O(\delta)$ by Lemmas~\ref{lem:partition} and~\ref{lem:contain}. Indeed multiplying by approximate involutions and then multiplying back loses at most the ranks of the residuals of their squares.

Inside $e$ use idempotents $p_S$ for nonempty subsets $S\subseteq L$, with $p_L=e$. Require $ep_S=p_Se=p_S$. Use additional idempotents $q_i$ in this corner for the $d+2$ outputs. They need not be disjoint. For the singleton idempotents write $p_j=p_{\{j\}}$. Require
\begin{equation}\label{eq:sums}
 p_Sp_j=p_j \quad(j\in S),\qquad
 p_S=\sum_{j\in S} p_j A_{Sj}.
\end{equation}
All matrix variables in the corner, other than explicitly named idempotents, have the form $euv e$ for fresh involutions $u,v$. The unit of the corner is $e$.

Use the equations $\Sigma$ and the output links of Section~5 as homogeneous integer linear equations between ranks of the indicated idempotents, clearing denominators and using the rank of $e$ for total dimension. We explain next how to express these by polynomial identities without giving the intermediate dimensions their own observed coordinates.

\subsection{Rectangular comparisons}

Represent a sum of ranks by a diagonal array $P$ of the corresponding idempotents with repetitions. For the other side write $Q$. Zero blocks can be used for an empty side. Take rectangular arrays $A,B$ of new corner variables of suitable sizes and impose
\begin{equation}\label{eq:rect}
       A=QAP,\quad B=PBQ,\quad BA=P,\quad AB=Q .
\end{equation}
These are finitely many entrywise polynomial identities. In an approximate model they imply equality of the two ranks to $O(\delta)$ by Lemma~\ref{lem:contain}, since the number of blocks is fixed. The constants may depend on $C_*$.

Conversely, suppose $P,Q$ are idempotents of ranks differing by $r$. Choose subspaces of their images of dimension the smaller rank and complementary subspaces inside their images. Use an isomorphism between the matched subspaces and its inverse, annihilate the unused subspaces, and precompose with the domain projections. The first two equations are exact, and the total rank loss in the inverse equations is $r$. Thus the method also works for approximating dimensions. It does not require the two ranges to be in general position or even to be disjoint.

Insert the equations \eqref{eq:comm}--\eqref{eq:kernel} in the same corner, replacing the unit by $e$. Use two additional corner idempotents $E,Y$ and require
\[
                  \rk E=\rk q_1,\qquad \rk Y=\rk q_2
\]
by \eqref{eq:rect}. Use separate matrix variables for all the other endomorphisms. Include the reversals of all the equations.

\begin{lemma}[Reading the corner]\label{lem:readcorner}
In approximate solutions the normalized ranks of the $q_i$ relative to the first block have all limiting values in $K$ as the relative error tends to zero. Moreover, for every $n\ge2$,
\[
 L_n(\rk q_1,\rk q_2)\le c_n D_0/4+O(\delta)
\]
with one error constant.
\end{lemma}
\begin{proof}
Repair $e$ to an idempotent and compress each supported variable to its image. The support equations and Lemma~\ref{lem:calc} show that all changes cost $O(\delta)$. Repair the individual idempotents inside the corner, keeping $p_L=e$. Use $W_j=\im p_j$ and $W_S=\sum_{j\in S}W_j$. On $W_S$ the map $e-p_S$ has rank $O(\delta)$, since its rank on each summand is bounded by the corresponding residual of the first equations in \eqref{eq:sums}. Thus
\[
              \dim W_S\le \rk p_S+O(\delta).
\]
In the other direction the right-hand side of the sum equation has image contained in $W_S$. Its difference from $p_S$ has rank $O(\delta)$. This gives the reverse inequality and, for $S=L$, shows that the singleton images span all but $O(\delta)$ dimensions of the corner.

By \eqref{eq:rect} the ranks obey the required linear constraints up to $O(\delta)$. On any sequence with $\delta/D_0\to0$ normalize the arrangements by their spans and pass to a convergent subsequence of the finite list of normalized dimensions. Since the span has dimension $D_0/4+O(\delta)$, the required equations hold in the limit with the claimed normalization. Theorem~\ref{th:chen} gives membership in $K$. Finally apply Theorem~\ref{th:chain} on the repaired corner and transfer by the two rectangular links. The factors $c_n$ and $2/(n-1)$ stay bounded.
\end{proof}

\subsection{Realizing words and reversed words together}

The reverse implication just proved needed only the original identities. For the forward implication we must satisfy their reversals too. Here a bilinear form is useful even though it is absent from the definition of a code.

\begin{lemma}\label{lem:form}
Given finitely many subspaces of a finite-dimensional space over a field of characteristic different from two, one can choose a nondegenerate symmetric bilinear form making each of them nondegenerate, after a finite scalar extension if necessary.
\end{lemma}
\begin{proof}
Include the ambient space in the list. With independent variables for the upper triangular entries of a symmetric Gram matrix, the restricted determinant for any one subspace is a nonzero polynomial. Extend a basis of that subspace to a full basis and choose the identity Gram matrix in the new basis to witness this. The product is nonzero. Over an infinite field some evaluation is nonzero, by induction on the number of variables. Over a finite field take a finite extension with more elements than the degree in any single variable, and use the same induction. The zero subspace contributes determinant one.
\end{proof}

Choose such a form for all sums in the approximating arrangements of Lemma~\ref{lem:links}. Take the orthogonal projections onto these sums for the $p_S$. For \eqref{eq:sums} compose $p_S$ with a linear section of the addition map from the external direct sum of the $W_j$ onto $W_S$ and use its components. Their images are already in the required singleton spaces. Choose an orthogonal basis of the whole space, available by diagonalizing the nonsingular symmetric form. In this basis the coordinate projections are self-adjoint. Use them for the output projections of the requisite rounded sizes and for the two triangular chain projections. The arbitrary linear maps on the chains need not be self-adjoint.

To implement each desired matrix $X$ on the first copy and its adjoint $X^\dagger$ in the reversed word, work on four copies of the same space. Let $u$ swap the first two copies and fix the others. On a pair of copies and then on two such pairs put
\[
 S=\begin{pmatrix}0&X^\dagger\\X&0\end{pmatrix},
 \qquad
 v=\begin{pmatrix}S&I\\I-S^2&-S\end{pmatrix}.
\]
The matrix $v$ squares to identity. The first corner of $uv$ is $X$, and that of $vu$ is $X^\dagger$. No symmetry assumption on $v$ is required. The variables $u,v$ occur in the matrix constraints only through these compressions. The equal-block swaps may be literal permutations of the copies. All named projections are self-adjoint for the orthogonal sum form.

Thus each reversed equation has residual of the same rank as the original, including the rectangular equations where reversal transposes the arrays. Restrict scalars back to the original field at the end if a finite extension was used. Every rank and the ambient dimension are multiplied by the same extension degree, and all rational dyadic coefficients come from the original field. We have proved existence of the required approximations over the specified field itself.

\subsection{Keeping hidden ranks out of the output}

The individual signs $2p_S-I$ would reveal the full rank vector. Different preimages of a point of $K$ can have different values of those ranks. We now remove that source of ambiguity.

For every original sign $x$ except the output signs $2q_i-I$, substitute a product $a_x b_x$ of two new signs. Retain the equation $(a_x b_x)^2=I$, and keep both the substituted equations and their reversals. The old algebraic consequences hold to $O(\delta)$ just by interpreting the word as the old variable. In particular no assumption is needed about its rank. In the forward models double all original operators diagonally and take
\[
          a_x=\begin{pmatrix}0&x\\x&0\end{pmatrix},
 \qquad   b_x=\begin{pmatrix}0&I\\I&0\end{pmatrix}.
\]
They square to identity and multiply in either order to $\diag(x,x)$. Both are balanced, meaning that their positive and negative events have equal ranks. For $a_x$ the two eigenspaces are the graphs of $x$ and $-x$, and likewise for $b_x$ with $I$.

The only single-sign positive proportions that the next construction needs in a forward solution are now
\[
                      \frac12,\qquad \frac{z_i}{4}
\]
in the limit, together with constants for signs forced to be constant. Here $z_i$ denotes the corresponding coordinate of $K$. We deliberately do not introduce a joint assignment measuring $a_x$ and $b_x$ together. Their product has the hidden sign's distribution. The next step must therefore implement equations in words even when their letters have no prescribed joint distribution.

\section{From signed words to events}\label{sec:words}

We now use only a finite list of polynomial equations in signs, closed under reversal, with coefficients in $\Z[1/2]$. The argument has two purposes. Every approximate solution of a finite system of partitions and conflicts must yield the required polynomial equations to linear accuracy. In the other direction, a particular family of polynomial solutions must give event rates that depend affinely on the output coordinates. The second requirement concerns the constructed family only. We later force those rates on all solutions.

\subsection{Partitions, signs and assignments}

An event is an idempotent. A conflict between $P$ and $Q$ requires $PQ=QP=0$. An event may belong to several partitions. Each partition consists of mutually conflicting parts summing to the identity. One may work in a corner with a specified smaller identity by adjoining a common complementary part to each partition. Every sign is represented by a binary partition $P_+,P_-$ with value $P_+-P_-$. A constant sign can use a zero part, forced by conflict with the unique part of a singleton partition. A negative sign interchanges the parts. When separate names are needed for equal events, match their binary partitions by conflicts with the opposite parts.

For a finite commuting family use a partition indexed by allowed sign assignments. An assignment part conflicts with the inconsistent binary part of every variable in the family. Multiplying the assignment sum on either side by a binary part identifies the latter with the sum of matching assignment parts. In detail, on a matching part $A$ one has $P_-A=AP_-=0$ for the opposite part, hence $P_+A=AP_+=A$ in the positive case. The same argument holds to linear accuracy. Consequently the represented signs commute and obey every product equation satisfied by the allowed assignments. Conversely, exact commuting involutions split into their joint sectors by multiplying the corresponding binary projections. This works over any field in which two is invertible.

At intermediate stages we also permit conjugacies $iji=k$ between signs. We eliminate these in Section~\ref{sec:doubling}. Bare commutations are implemented by pair assignments. It is important to specify which larger assignments are actually used.

\subsection{Encoding a sum of words}

Clear denominators in every equation and move terms to one side. Repeat words according to the absolute values of the integer coefficients, giving each occurrence a sign. Double the resulting sum and pad by opposite pairs $I,-I$ to a common number $M=2^a$ of summands with $a\ge1$. The doubling is harmless in the current characteristics. Pad lengths by positive identity letters to a common positive length. The whole sign of a word can be attached to its first letter.

Introduce signs $Z_j,F_j$ for $1\le j\le a$. Signs belonging to different pairs commute. Within a pair impose
\[
                         F_j Z_j F_j=-Z_j.
\]
Require all these signs to commute with the input signs. Use one full assignment for the $Z$ family and one for the $F$ family. Require only pair assignments for the other commutations just stated. Let $E_s$ be the joint $Z$ event indexed by $s\in\{0,1\}^a$, using the sign $(-1)^{s_j}$. Let $Q$ be the joint positive event of the flips $F_j$. Then
\[
  F^t=\prod_j F_j^{t_j},\qquad
  Q=M^{-1}\sum_t F^t,\qquad F^t E_s F^t=E_{s+t},
\]
where the subscripts use binary addition. Each formula follows by expanding the commuting sign products. In particular
\begin{equation}\label{eq:average}
            QE_sQ=Q/M,\qquad E_sQE_s=E_s/M.
\end{equation}
For the first equality all the left sides agree by translation and sum to $Q$. For the second, only the identity translation survives compression.

For each word position introduce a sign controlled by $s$. Give this sign a joint assignment with the $Z$ family. Each sector-and-sign part must conflict with the wrong binary part of the input letter required in that sector, switching signs for a negative letter. The two controlled parts in that sector sum to $E_s$. The specified input sign commutes with $E_s$. Multiplying the sum by either prescribed part on both sides therefore gives precisely the desired sector restriction. This procedure never measures two different input letters together.

The product of the controlled signs in word order is consequently
\[
                           W=\sum_s E_s w_s
\]
for the prescribed signed words $w_s$. Begin with $2Q-I$ and use successive conjugacies by the controls in reverse order. The resulting sign has positive event $WQW^{-1}$. Require it to conflict with $Q$. The two orders of the conflict give exactly
\[
                      QWQ=0,\qquad QW^{-1}Q=0 .
\]
Indeed right multiplication by $W$ and left multiplication by $W^{-1}$ remove the outside factors from the two products.

\begin{lemma}\label{lem:words}
The encoded equations imply $\sum_s w_s=0$ and its reversal. Each recovered residual has rank $O(\delta)$ if the event and conjugacy residuals have rank $O(\delta)$.
\end{lemma}
\begin{proof}
The words commute with the flips and sectors. By \eqref{eq:average}, $QWQ=M^{-1}(\sum_s w_s)Q$. Sandwiching by $E_t$ and using \eqref{eq:average} again yields $(\sum_s w_s)E_t=0$. Sum over $t$. The inverse product has words $w_s^{-1}$, obtained by reversing the signed words in involutions. Apply the identical argument. For approximate models write each inverse as the reverse product of signs. The cancellation identities still hold modulo $O(\delta)$ by Lemma~\ref{lem:calc}. All operations are finite and the only scalar divisions use units that are powers of two.
\end{proof}

\subsection{Forward realization and the observed rates}

Tensor the input space with the coordinate space of binary strings of length $a$. Take $Z_j$ diagonal with the indicated signs and let $F_j$ flip bit $j$. Use direct sums of the indicated input signs for the controls. The conjugations are literal conjugations, so the two conflicts hold to the required accuracy by the word equations and their reversals. One may start with exact involutions in the forward approximations, as in Section~\ref{sec:corner}.

Each joint sector of either whole family has fraction $1/M$. For the flip family this follows, for example, by the invertible binary character table, whose product with its transpose is $M I$. Pairs on different factors give product distributions. Each sector-and-control assignment has fraction $1/M$ times the relevant input marginal, possibly complemented. Every intermediate conjugate of $2Q-I$ has positive fraction $1/M$. Thus all event proportions used at this stage in the chosen models are rational affine functions of the initial marginals. No product of two varying marginals is needed, since in each product at least one factor has constant distribution.

\section{Eliminating the remaining conjugacies}\label{sec:doubling}

We give both enlargements explicitly. Besides verifying the identities from the solution-group construction of Slofstra~\cite{Slofstra}, we must keep track of the proportions of all intermediate assignment parts. Those proportions become actual coordinates of a rate vector.

\subsection{First enlargement}

Retain the existing partitions and conflicts. For each sign $x$ that participates in a conjugacy introduce $y_x,z_x,w_x$ and one common sign $f$. Require
\[
 x=y_xz_x=fw_x,\qquad y_xz_u=z_u y_x,\qquad f y_x f=z_x ,
\]
with the two factors of each defining product commuting. Replace $aba=c$ by
\[
                         w_a y_b w_a=z_c.
\]
Conjugating this by $f$ gives $w_a z_b w_a=y_c$. Multiplication then gives $w_a b w_a=c$, since $y_c$ commutes with $z_c$. As $f$ interchanges the two factors of $c$, it fixes $c$ by conjugation. We obtain $aba=c$ using $a=fw_a=w_a f$. In the reverse implication errors propagate through this fixed sequence of products.

For matrices $g,h$ write
\[
                  D(g,h)=\begin{pmatrix}0&g\\ h&0\end{pmatrix}.
\]
Duplicate the old matrices diagonally and choose
\[
 y_x=\diag(x,I),\quad z_x=\diag(I,x),\quad
 f=D(I,I),\quad w_x=D(x,x).
\]
In these formulas the right-hand $x$ is the original matrix before duplication. The equations hold by block multiplication. The new conjugacies all have the form $iji=k$ with $j,k$ commuting and placed on disjoint active blocks in this realization. This last fact will determine the rates in the next enlargement.

If $\lambda_x$ is the positive fraction of $x$, the two new diagonal signs have fraction $(1+\lambda_x)/2$. For $y_x,z_u$ the double-negative part is zero, and the two single-negative parts have proportions $(1-\lambda_x)/2$ and $(1-\lambda_u)/2$. These data determine all four assignment sizes. Both $f$ and $w_x$ are balanced. For a commuting triple of signs with product $I$ the four allowed assignment proportions are determined by the three marginals and the total mass. For instance if the positive proportions are $a,b,c$, then the all-positive part is $(a+b+c-1)/2$ and the other parts are obtained by subtraction from the marginals. This calculation takes place over the reals in fractions of dimensions.

\subsection{Second enlargement}

For each remaining relation $iji=k$ introduce seven signs $u_1,\ldots,u_7$. Use the following commuting triples, each with product $I$:
\[
\begin{array}{lll}
 (i,u_1,u_2),&(j,u_2,u_3),&(u_3,u_4,u_5),\\
 (i,u_5,u_6),&(k,u_6,u_7),&(u_1,u_4,u_7).
\end{array}
\]
They imply
\[
 iji=u_1u_3u_5u_6=u_1u_4u_6=u_7u_6=k.
\]
For the first step use $i=u_1u_2=u_5u_6$ and $u_2j=u_3$. Again only fixed products are used.

Double the space once for all these relations and repeat every preceding matrix diagonally. Set, in order,
\begin{align*}
 u_1&=D(i,i),& u_2&=D(I,I),\\
 u_3&=D(j,j),& u_4&=D(ji,ij),\\
 u_5&=\diag(jij,i),& u_6&=\diag(jk,I),\\
 u_7&=\diag(j,k).
\end{align*}
The right-hand sides use the operators from before this second doubling. The relations $iji=k$ and $jk=kj$ give the six products in order. For clarity, the third product is $\diag(jij,i)$, and the fourth is $\diag(ijij,I)=\diag(kj,I)$. The fifth is $\diag(kjk,k)=\diag(j,k)$, and the last is $\diag(j,iji)$. With exact equations all entries are involutions, so each product being its own inverse gives commutation of the factors.

The first four new signs are balanced. The fifth has the positive proportion of $i$, the sixth has fraction $(1+\lambda_{jk})/2$ and the last has fraction $(\lambda_j+\lambda_k)/2$. The joint distribution giving $\lambda_{jk}$ is already known from the disjoint blocks. The triple formula in the first enlargement now supplies every rate.

\subsection{Approximate forward models}

The use of commuting assignments in these two enlargements requires a little care when the input equations hold only to vanishing relative rank error. We give the details to cover also approximations of matrices in unbounded dimension.

\begin{lemma}\label{lem:asymassign}
For a fixed finite family of signs satisfying the square, commutation and signed product equations of a commuting assignment up to $O(\delta)$, the assignment can be supplied with all event equations true up to $O(\delta)$. If the limiting marginals determine its distribution, the resulting assignment ranks have those limiting proportions.
\end{lemma}
\begin{proof}
For each allowed pattern take the product in fixed order of the matching positive and negative events. Reordering the factors of any of these finitely many expressions costs $O(\delta)$. Products are approximately idempotent, and distinct products approximately annihilate each other by bringing a disagreeing pair together. The sum over \emph{all} patterns is the identity by distributivity. A forbidden pattern violating a product equation has rank $O(\delta)$: multiply the equation by the pattern product. The two signs of the product then give twice that pattern up to rank error. Since two is invertible it can be discarded. The resulting parts sum to identity to the required accuracy. Their marginals agree with the given parts to the same accuracy by summation. Lemma~\ref{lem:partition} gives the statement about ranks.
\end{proof}

This argument applies separately to each assignment sharing the same binary events. It requires no global approximation by commuting operators. The direct block formulas also give the asserted marginal ranks modulo negligible errors. For example $D(g,h)$ with $gh\simeq hg\simeq I$ is balanced to this accuracy, by conjugating it to its negative with $\diag(I,-I)$ and using the two complementary parts. This completes the reduction to partitions and conflicts.

\section{Making every auxiliary rate unique}\label{sec:rigidity}

At this stage the displayed forward solutions give a list of affine functions for all event proportions. Arbitrary solutions need not have those same proportions. We now impose those affine equations themselves. To avoid introducing a new set of unconstrained ranks, we need a dimension comparison whose own events have forced ranks.

\subsection{Comparing two disjoint parts}

Let $P,Q$ be disjoint parts, meaning both products vanish, with sum $J$. Use the algebra with unit $J$. In this corner form a three by three square of binary signs, each row and column commuting with product $+J$ except for the last column, whose product is $-J$. Use one assignment partition for each of the six lines. Set the first sign equal to $P-Q$, with binary parts exactly $P,Q$. This is the parity pattern of the Peres--Mermin square~\cite{Peres,Mermin}.

Here and below a corner partition is implemented by adjoining the complementary event $I-J$ to its list. A sum $J$ of disjoint events can be named by a fresh complement $J'$ and the two lists consisting of the summands with $J'$, and of $J,J'$. These instructions use only partitions and conflicts.

\begin{lemma}\label{lem:square}
The square forces $\rk P=\rk Q+O(\delta)$ at residual size $O(\delta)$. Every binary part has rank $\rk J/2+O(\delta)$ and each allowed assignment in a line has rank $\rk J/4+O(\delta)$. Conversely any two disjoint idempotents of equal even rank admit such a square exactly.
\end{lemma}
\begin{proof}
Work with the corner identity. Modulo errors the square has the form
\[
 \begin{pmatrix}
 A&B&AB\\
 C&D&CD\\
 AC&BD&ACBD
 \end{pmatrix},
 \qquad ACBD=-ABCD .
\]
Cancel $A$ and $D$ to obtain $CB=-BC$. Commutation of $AC$ and $BD$ gives $-ABCD=BDAC$. Move $B$ to the front on the left and move $C$ to the end there, using $AB=BA$ and $CD=DC$. Cancel $B,C$ to get $AD=-DA$. Each remaining pair among the four generators commutes. Thus the generators come in two anticommuting pairs, with commutation across pairs.

Every sign in the square is up to sign a nonempty product of distinct generators. Conjugate by the partner of one occurring generator. Only that factor changes sign. Hence conjugation interchanges the two parts, and multiplication back shows equality of their ranks up to $O(\delta)$. For each line the binary marginals and the product equation determine the four assignment ranks as in Section~\ref{sec:doubling}, negating one sign in a line of negative parity. They are all one quarter of the corner rank up to the stated errors. All algebraic cancellations use a fixed number of multiplications. If the corner is approximate, repair $J$ and compress first using the partition relations.

Conversely take
\[
     Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},
 \qquad X=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
On two binary factors put $A=Z\otimes I$, $D=X\otimes I$, $B=I\otimes Z$, $C=I\otimes X$. The displayed square then has the required products. Repeat with a multiplicity space of dimension $\rk P/2$. By a change of basis in $\im J$ match the two eigenspaces of $A$ with the prescribed images of $P,Q$. On the common complementary space use the zero corner. When both ranks vanish the entire corner is zero.
\end{proof}

\subsection{A finite list of comparisons}

Let $D_0$ now denote the dimension of a principal block containing every event constructed up to Section~\ref{sec:doubling}. In that block let the events be $A_1,\ldots,A_s$, with the designated output events among them. Impose a finite list of rational equations among the ranks and $D_0$. Clear denominators and put all coefficients on their respective positive sides. We use the following construction even when the same event occurs repeatedly.

\begin{enumerate}
\item For each occurrence of a summand reserve a fresh spare block. Take at least one spare block. Partition the whole space into the principal and spare blocks and compare every spare block with the principal one by Lemma~\ref{lem:square}.
\item In each designated spare block form a split into a copy and its remainder. Compare the copy to the specified event in the principal block by a square. For the summand $D_0$ take the entire spare block.
\item Name the sum of the copies on each side of each equation. Since all occurrences are distinct, the two sums have disjoint supports. Compare the two sums by one more square. A side with no terms is represented by zero.
\end{enumerate}

Every previous partition inside the principal block is augmented by its complement in the whole space. Each new split and sum uses partitions with the appropriate complement as above. Conflicts between parts of disjoint blocks follow from their supports, or can be imposed directly. The total number of blocks including the principal one will be denoted by $b_0$.

\begin{proposition}\label{prop:compare}
In models on dimension $D$ with residuals of rank $O(\delta)$, the principal block has rank $D/b_0+O(\delta)$ and every prescribed equation holds with additive error $O(\delta)$. Every added rank is a fixed rational linear function of the principal ranks and the principal dimension, up to $O(\delta)$. Conversely any sequence of principal models satisfying the equations to vanishing relative error extends after amplification to models of all the comparisons with vanishing relative error.
\end{proposition}
\begin{proof}
For the reverse inequalities use the block partition and the first group of equalities. Additivity for disjoint parts and the other squares give each equation. The spare splits have their ranks fixed by the copy comparisons, so the sums are fixed. The internal binary and assignment ranks of each square are forced by Lemma~\ref{lem:square}. The complements are determined as differences from the appropriate identity. These formulas prove the assertion for all auxiliary coordinates.

For the forward direction repair the principal events individually, with a negligible relative change. Duplicate everything to ensure even ranks. Give each spare block the principal block dimension exactly, and place exact coordinate copies of the desired ranks in it. All comparisons with these blocks and copies have exact squares. In a final comparison, if the two disjoint sums have unequal ranks, discard from the larger range a subspace of dimension the difference. This difference is even and negligible relative to $D$. Use an idempotent onto the remaining part with kernel containing the old kernel and the discarded subspace. Perform the comparison on the two equal reduced parts. When the prescribed names are restored, all equations of that square still hold up to negligible relative rank error, including those using its complementary corner. The restoration does not change any other comparison. There are only finitely many equations.
\end{proof}

\subsection{Applying the comparison once}

Each desired principal proportion is a rational affine function of $z$. Replace $z_i$ by four times the positive proportion of the corresponding output sign in the principal block. Multiply through by $D_0$. These are exactly the rational homogeneous equations handled by Proposition~\ref{prop:compare}. This step is performed once. The new square events require no further system of prescribed distributions.

Write
\[
                           b=4b_0 .
\]
Use $A_x,A_y,A_i'$ for the two initial and $d$ data output events, respectively. In full-space proportions the readout is
\[
          (\rk A_x,\rk A_y,\rk A_1',\ldots,\rk A_d')/D
                            =z/b
\]
in the limiting models. The variables $z$ here include the first two coordinates of $K$. The rank of each of the other events divided by $D$ is fixed rational affine in $z$.

\begin{theorem}[Event system]\label{th:events}
There is a finite family of events with partitions and conflicts having the following properties over all fields of characteristic different from two.
\begin{enumerate}
\item For each $z\in A_m$ there are solutions up to vanishing relative rank errors with readout $z/b$ in the limit.
\item Every sequence of approximate solutions with vanishing relative errors and convergent normalized ranks has readout $z/b$ for some $z\in K$. Every limiting event proportion is the same prescribed affine function of $z$ in both directions.
\item If all residuals have rank at most $\delta$ in dimension $D$, then for every $n\ge2$
\[
 b L_n(\rk A_x,\rk A_y)\le c_n D+C_1\delta
\]
with one constant $C_1$.
\end{enumerate}
\end{theorem}
\begin{proof}
Apply the forward constructions starting at Lemma~\ref{lem:links}. The four-copy step makes the output proportion $z_i/4$. The subsequent duplications and tensor products repeat each output, hence preserve its proportion. The comparison blocks give the final factor $1/b_0$.

Conversely repair the principal idempotent and compress its supported events. Proposition~\ref{prop:compare} forces the rate identities. The two conjugacy eliminations, Lemma~\ref{lem:words} and the substitution of two signs per hidden input give the original corner equations modulo $O(\delta)$. All compression losses are bounded by fixed support residuals. Lemma~\ref{lem:readcorner} now applies with principal dimension $D/b_0+O(\delta)$. For the last bound, no division by the principal dimension is needed. Substitute this dimension into the unnormalized estimate, use $c_n\le1$, and multiply by $4b_0$. This also covers finite models with a vanishing principal block when the deficit is large.
\end{proof}

\subsection{Partitions of length three}

For the graph it is convenient that every partition have exactly three entries. Pad small lists with a zero event. We allow a self-conflict for zero, meaning that an event is required to annihilate itself. This implies it vanishes up to the error in idempotence and self-conflict. There will be no loop in the graph.

In a list longer than three, replace two parts $P,Q$ by a new part $S$ and add lists
\[
                         (S,T,0),\quad (P,Q,T).
\]
They force $S=P+Q$ up to the partition errors. Conversely take these sums and complements for the new parts. A conflict with $S$ gives a conflict with each of $P,Q$, since both are supported in $S$. Iterating gives triples with every added rank fixed as a sum or complement, and preserves the estimates of Theorem~\ref{th:events} up to a fixed constant. Add a trivial triple if needed so that at least one triple is present. Repeated names can be replaced by copies constrained equal through binary partitions. These copies have the same prescribed ranks.

\section{A graph with three unknown neighbors}\label{sec:graph}

We construct $H$, the graph of unknown pairs. We keep all its vertices as receivers. Write $k$ for the coding field and $c$ for the broadcast length. We first record two elementary facts that are independent of characteristic.

\begin{lemma}[Linear decoding]\label{lem:decode}
A rate vector with lengths $(m_v)$ and broadcast length $c$ is realized precisely when there are idempotents $P_v$ on $k^c$ of ranks $m_v$ satisfying $P_vP_u=0$ in both directions along each edge of $H$.
\end{lemma}
\begin{proof}
For each vertex let $U_v$ be the image of the encoder restricted to its own input space. This restriction is injective, and
\[
                U_v\cap\sum_{u\sim_H v} U_u=0 .
\]
Otherwise changing the demanded message by a nonzero vector could be canceled by changes in unknown messages while preserving all known messages and the broadcast. This argument allows an arbitrary decoder. Project onto $U_v$ with kernel containing the sum on the right. Such a projection exists by extending a basis of the direct sum. The projections have the required products.

Conversely embed messages by any isomorphisms onto $\im P_v$ and add the images. Receiver $v$ subtracts the contributions of the messages it knows. Its own projection kills each remaining undesired contribution, and the inverse of the embedding recovers its input. This yields even linear decoders.
\end{proof}

\begin{lemma}[Cycle bound]\label{lem:cycle}
For any simple cycle of length $q$ in $H$,
\[
                    \sum_{v\text{ on cycle}}m_v\le
                        c\lfloor q/2\rfloor.
\]
\end{lemma}
\begin{proof}
Neighboring images are disjoint by the decoding criterion, giving $m_u+m_v\le c$. Pairing gives the even case. For the odd case index the vertices $0,\ldots,2l$ around the cycle. Use the directed dimension difference
\[
                   d(A,B)=\dim(A+B)-\dim B .
\]
It satisfies the triangle inequality, since $d(A,C)$ is at most $\dim(A+B+C)-\dim C$, and the increment of adding $A$ to $B+C$ is at most the increment of adding it to $B$. With $U_i=\im P_i$,
\begin{align*}
 m_0&=d(U_0,U_{2l})\\
 &\le\sum_{j=0}^{l-1}d(U_{2j},U_{2j+2})\\
 &\le\sum_{j=0}^{l-1}(c-m_{2j+1}-m_{2j+2}).
\end{align*}
For the last inequality the middle image $U_{2j+1}$ meets the sum of its two neighboring images trivially, by the same projection that proves decodability. Rearranging gives the claim.
\end{proof}

\subsection{Construction of the cycles}

For each event $P$ create two long even cycles. Around each use formal labels $P,I-P$ alternately. We call these positive and negative positions. No equations between a priori different vertices are assumed. We will deduce agreement of the rate labels from near equality in the cycle bounds.

Use each position at most once for an additional edge. The following instructions describe all additional edges.
\begin{enumerate}
\item Between the two even cycles of one event join a positive position in the first to a negative position in the second and a positive position in the second to a negative position in the first.
\item For each required conflict and each pair of entries of a triple, join positive positions of the corresponding event cycles. Use different cycles for a self-conflict.
\item For each triple $(P,Q,R)$ take a new cycle of length $g=2l+1$. In cyclic order give it the formal labels
\[
                    (P,I-P)^{l-1},\ P,\ Q,\ R .
\]
Here the exponent denotes repetition of a pair of positions. For every position add an edge to a position with the complementary label on the corresponding even cycles.
\end{enumerate}
For $g=3$ the repeated part is empty. The number of ports required on an even cycle is finite. Arrange successive used positions at cyclic distances greater than $2g$ in the sense that each intervening arc has more than $2g$ edges. This is possible with prescribed signs by choosing the parity of each arc and then increasing its length by an even number. The closing arc has the correct parity for even total length. Choose every even cycle longer than $2g$.

The partition cycles are induced, and the extra edges form a matching. No loop is introduced, even at a zero event. Degrees are at most three. Every cycle using an added edge passes through an even cycle between distinct used positions, since there are no extra odd-to-odd edges and a simple cycle cannot immediately reverse an edge. Such a cycle has length greater than $g$. There is at least one odd partition cycle, proving the girth assertion.

\subsection{The symmetric rate}

Map each odd partition cycle in cyclic order onto $C_g$. On the even cycles, first assign images at the matching endpoints. Each endpoint receives an image adjacent to that of its matched partner. This is possible independently for each matching edge. Between consecutive used positions extend along a walk of the required length between the two prescribed images. In $C_g$ one can use a shortest path, insert a full odd circuit to adjust parity if needed, and then backtrack to fill any remaining even length. A length above $2g$ suffices. Unused even cycles may be mapped alternately to the endpoints of an edge.

An independent set of $C_g$ pulls back to an independent set of $H$. Use the $g$ translates of an independent set of size $l$ on $C_g$. Each vertex belongs to exactly $l$ of the pulled-back sets, counted with multiplicity. For each set broadcast a single sum, assigning a fresh message symbol at every included vertex. Each other included vertex is known at that receiver. Thus $g$ transmissions suffice for $l$ symbols per vertex over every field. The induced odd cycle gives the lower bound by Lemma~\ref{lem:cycle}. This proves the equal-length assertion independently of any rank universality result.

\section{A linear estimate at the sum boundary}

Let $\mathcal C$ be the specified partition into cycles, and write
\[
         S=\sum_{C\in\mathcal C}\lfloor |C|/2\rfloor,\qquad
         \delta=c S-\sum_{v\in V}m_v .
\]
For any code $\delta\ge0$. The individual cycle deficits are nonnegative and sum to $\delta$. In particular each is at most $\delta$. In this section $O(\delta)$ has the meaning of Section~\ref{sec:errors}. In particular its constant can depend on the graph but cannot depend on the choice of $n$ in the supporting inequalities.

\begin{proposition}\label{prop:decodeevents}
Given a code, one can take a positive position per event as its representative so that every event equation of Theorem~\ref{th:events}, in triple form, has residual rank $O(\delta)$. All other positions agree with the prescribed labels up to rank $O(\delta)$.
\end{proposition}
\begin{proof}
Write $P_v$ for the actual projections of Lemma~\ref{lem:decode}. For neighbors the rank of $I-P_v-P_u$ is exactly $c-m_v-m_u$, since the two idempotents annihilate each other. On an even cycle these nonnegative slacks sum to twice its deficit. Thus each successive projection is within rank $2\delta$ of the complement of its predecessor. Traveling around the fixed cycle makes all its positive positions agree up to $O(\delta)$, and likewise for the negative positions.

Let $P,P'$ be positive representatives on the two cycles of one event. The two matching edges give
\[
           P(I-P')\simeq (I-P')P\simeq0,\qquad
           P'(I-P)\simeq (I-P)P'\simeq0 .
\]
In particular $P\simeq PP'\simeq P'$. Choose one of them as the event. All specified conflicts now hold to linear accuracy by the extra edges joining positives. This includes self-conflicts and the pairwise products inside triples.

Consider the odd cycle of a triple $(P,Q,R)$. Each position has actual projection $A$ supported in its prescribed label $B$ up to error, since its matching neighbor is within rank $O(\delta)$ of $I-B$. Thus $A\preceq B$. The label dimensions on that cycle sum to
\[
       (l-1)c+\rk P+\rk Q+\rk R\le lc+O(\delta)
\]
by Lemma~\ref{lem:partition}. On the other hand the sum of actual dimensions is at least $lc-\delta$. Every difference $\rk B-\rk A$ is bounded below by $-O(\delta)$. There are only $g$ terms, so every difference is also bounded above by $O(\delta)$. Lemma~\ref{lem:contain} gives $A\simeq B$ at each position.

We also obtain $\rk P+\rk Q+\rk R=c+O(\delta)$. The same partition lemma proves $P+Q+R\simeq I$. Recovering longer partitions from the finite list of triples preserves the bounds. This proves both assertions.
\end{proof}

\begin{proposition}\label{prop:liftgraph}
Every forward sequence of event systems in Theorem~\ref{th:events} gives a point of $\cB_k(G)$ of sum $S$ with the prescribed event proportions at positive positions and the corresponding label proportions everywhere.
\end{proposition}
\begin{proof}
Assign the label operators to all vertices in the common event space. Consecutive even labels annihilate one another up to vanishing relative error. Consecutive odd labels are complements or mutually conflicting parts of a triple. The matching edges impose only the same complementary products and the specified conflicts. Lemma~\ref{lem:trim} changes these operators to exact graph projections at a vanishing relative rank cost. The decoder lemma gives actual codes. The label ranks in the even cycles sum in the limit to half the length. On each odd cycle they sum to $l$ by the triple partition, proving the assertion.
\end{proof}

Let $r_x,r_y$ be the rates at chosen positive positions of $A_x,A_y$. The other designated receivers read the $d$ remaining data events. No two chosen positions coincide.

\begin{corollary}\label{cor:penalty}
On $\cB_k(G)$ one has
\begin{equation}\label{eq:penalty}
 b L_n(r_x,r_y)\le c_n+C_2\left(S-\sum_v r_v\right)
                       \qquad(n\ge2)
\end{equation}
with one constant over all indicated fields. At sum $S$, the rate vector equals a fixed rational affine map $J(z)$ for a $z\in K$ recovered by multiplying the designated rates by $b$. Each $z\in A_m$ occurs.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:decodeevents} and Theorem~\ref{th:events} in dimension $c$. Divide by $c$ and pass to the closure for each $n$. For a sum-optimal limit take any sequence of codes converging to its rates. Then $\delta/c$ tends to zero. Every event representative is a chosen position, and all positions therefore have the required limiting proportions by the same results. The affine formulas consist of taking the prescribed event proportions, their complements, and the labels on odd cycles. Proposition~\ref{prop:liftgraph} supplies the converse on each generating component.
\end{proof}

\subsection{Selecting a face without prior optimization}

We can now prove Theorem~\ref{main:graph}. Fix an integer $M>C_2$ so large that $M>b$ and
\[
                       \frac{M+2b}{M-b}\le1+\epsilon.
\]
Consider the objective
\[
              \Phi_p(r)=M\sum_v r_v+b(p r_x-r_y).
\]
Divide by $M-b$ to get the actual prices. All receivers except the two distinguished ones have price $M/(M-b)$. The second distinguished price equals one. The first equals $(M+bp)/(M-b)$. These are the required positive prices. A common scalar division leaves the maximizing set unchanged.

For $p\in I_m$, combine the adjacent inequalities in \eqref{eq:penalty} to obtain
\begin{equation}\label{eq:gap}
 MS+s_m(p)-\Phi_p(r)
 \ \ge\ (M-C_2)\left(S-\sum_v r_v\right).
\end{equation}
For $u\in P_m$ the point $J(x_m,y_m,x_m u)$ attains the left-hand target by Corollary~\ref{cor:penalty}. Every optimizer must have sum $S$. At that sum its readout $z$ belongs to $K$, and equality of the objective forces $z\in\conv A_m$ by Lemma~\ref{lem:effective}. For convex $P_m$, $A_m$ is already convex. Consequently
\[
       \cF_k(G,w(p))=\{J(x_m,y_m,x_m u):u\in P_m\}.
\]
The inverse multiplies the last $d$ designated rates by $b/x_m$. This also proves field independence and uniqueness of the auxiliary rates. The estimates involve only finite constructions with fixed integer sizes and the uniform bound of Theorem~\ref{th:chain}. For a fixed host one can hardwire $M,b$ and the affine functions into the price rule. The price rule never tests nonemptiness of $P_m$. This finishes the proof of Theorem~\ref{main:graph}.

\subsection{What a near optimizer determines}

The proof gives an error statement on actual codes. Let $p\in I_m$ and write
\[
 p=\lambda\,2/(m-1)+(1-\lambda)\,2/m,\quad 0<\lambda<1.
\]
If $\Phi_p$ is within $\tau$ of $MS+s_m(p)$, put $\sigma=S-\sum_v r_v$. The two corrected slacks
\[
          d_j=c_j+C_2\sigma-bL_j(r_x,r_y),\quad j=m,m+1
\]
are nonnegative. Direct subtraction shows that
\[
       (M-C_2)\sigma+\lambda d_m+(1-\lambda)d_{m+1}\le\tau.
\]
The two linear equations for $br_x,br_y$ have determinant of absolute value $2/(m(m-1))$. It follows, for example, that
\[
 |br_x-x_m|\le\frac{m(m-1)}{2}
             \left(\frac{\tau}{\lambda}+\frac{\tau}{1-\lambda}\right).
\]
For the second coordinate, substitution in the first slack gives
\[
 |br_y-y_m|\le\frac{2|br_x-x_m|}{m-1}
       +\frac{\tau}{\lambda}+\frac{C_2\tau}{M-C_2}.
\]
The constants for recovering a particular pair deteriorate near interval boundaries. This behavior is consistent with the uniform penalty: the latter controls the loss in the sum, which is a different quantity. These estimates do not assert an effective modulus of distance to the unknown data set $P_m$.

\section{Encoding maps by subspaces over arbitrary fields}

We turn to Theorem~\ref{main:flag}. The graph proof uses binary sign decompositions and therefore excludes characteristic two. For subspace terms we can express the equations by graphs of maps instead. The extra variables this requires will be removed by one cyclic substitution.

For subspaces $A,B$ in a common finite-dimensional space write
\[
       \partial(A,B)=\dim A+\dim B-2\dim(A\cap B).
\]
This is the sum of the two directed dimension differences used in Lemma~\ref{lem:cycle}. It is a metric. Adding a fixed subspace or intersecting with a fixed subspace does not increase it. Indeed for $A\subseteq B$ the first claim follows from a quotient surjection, the second from an injection of quotients. For general $A,B$ compare through $A\cap B$ and use the triangle inequality. Thus changing finitely many inputs of a fixed term by $O(q)$ in this distance changes its output by $O(q)$. Here and in this part the constants may depend on the finite list of terms but are independent of dimensions and fields.

\subsection{The finite tests}

We first give an uncompressed description. The tests allowed are
\begin{enumerate}
\item a containment $A\subseteq B$ of terms, at cost $\dim(A+B)-\dim B$,
\item disjointness $A\cap B=0$, at cost $\dim(A\cap B)$,
\item a rational homogeneous linear inequality on dimensions of terms, at cost the positive part of its violation after clearing denominators.
\end{enumerate}
Equalities use both directions. All costs are nonnegative. Denote their sum by $q$. We may use a specified input as a formal zero by testing that its dimension vanishes. We can also express a zero map from one coordinate to another by the source coordinate itself as a relation. We never need a named complement operation on subspaces.

Use the arrangement variables of Theorem~\ref{th:chen} for $K$ and let $W$ be their sum. Use independent variables for $d+2$ output spaces $O_i$ contained in $W$. Impose the linear rank constraints from that theorem and
\[
                 \dim O_i=C_*\dim U_{Y_i}.
\]
Place two additional slots $W_2,W_3$ alongside $W_1=W$. Require each new slot disjoint from the sum of all preceding slots. Require all extra variables contained in $W_1+W_2+W_3$. For identifying slots $1,2$ and $1,3$ take relations in their pair sums required to complement both axes. A complement test consists of disjointness from the axis and the inclusion of the pair sum in the sum of that axis with the relation. In a genuine direct sum these conditions say that the relation is the graph of an isomorphism, with a choice of minus sign specified below.

\subsection{Composition and transport}

Represent $A:W_i\to W_j$ by
\[
                   G_{ij}(A)=\{w-Aw:w\in W_i\}.
\]
Require containment in $W_i+W_j$ and complementation to the target axis $W_j$ there. In the exact case this gives a unique linear map by projecting to the source. Use a fresh such variable on slots $1,2$ for each of the maps of Section~4 except $B$, whose equation we replace by the numerical inequality of Theorem~\ref{th:chain}. Also use a variable for $F$ which is to represent $I-E$.

For three distinct slots, composition is the term
\begin{equation}\label{eq:compose}
    (G_{ij}(A)+G_{jk}(B))\cap(W_i+W_k)=G_{ik}(BA).
\end{equation}
To see this, the middle coordinates of $w-Aw+u-Bu$ cancel just when $u=Aw$. The same formula is valid in characteristic two. Use the identifying relations as identities in the chosen coordinates. Read in reverse order, a graph of an isomorphism is the graph of its inverse. This follows by multiplying the vector by $-1$. Composing the two identifying links supplies the link between slots two and three.

Any ordered pair of distinct slots can be reached from any other by changing one endpoint at a time. For example the six ordered pairs form the cycle
\[
           12,\ 13,\ 23,\ 21,\ 31,\ 32,\ 12 .
\]
To change the target compose with an identifying map on the left, and to change the source compose on the right. Therefore each product of a fixed finite number of endomorphisms is represented by a term. Use \eqref{eq:compose} recursively, transporting the outputs back to slots $1,2$. The image dimension of a map is the dimension of the term
\[
                       (G_{12}(A)+W_1)\cap W_2 .
\]
Equality of two graph terms is tested by the two containments.

Use the commutations, products and idempotence equations of Section~4, replacing $I-E$ with $F$, omitting the equation involving $B$, and adding
\[
       F^2=F,\qquad EF=FE=0,\qquad
       \rk E+\rk F=\dim W .
\]
Include the numerical inequality $\rk E-\rk(TE)\le\rk Y$ and equate $\rk E,\rk Y$ to $\dim O_1,\dim O_2$. These are all finite tests of the three indicated kinds.

\begin{proposition}\label{prop:subspace-errors}
Write $w=\dim W$ and let $w'$ be the dimension of the span of all input variables so far. For arbitrary inputs of total cost $q$ one has $w'=3w+O(q)$ and
\[
 L_n(\dim O_1,\dim O_2)\le c_n w+O(q)\qquad(n\ge2)
\]
with a uniform constant. If $w'>0$ and $q/w'\to0$, all limit points of $(\dim O_i/w)_i$ lie in $K$. Conversely all generating components $A_m$ occur in such limits.
\end{proposition}
\begin{proof}
The two identifying graphs have dimensions $w+O(q)$ by comparing their sums with $W_2,W_3$ to the pair spans and using the tested intersections. Comparing with $W_1$ gives $\dim W_i=w+O(q)$ for $i=2,3$. Successive disjointness gives the total span estimate, since each of the fixed number of extra inputs adds at most its failed containment cost beyond the three slots.

Keep $W_1$ unchanged. Trim $W_2$ to a complement of its intersection with $W_1$ and $W_3$ to a complement of its intersection with the original $W_1+W_2$. These changes cost at most $q$ each. Trim or enlarge the latter two spaces to dimension $w$, using fresh independent directions for enlargements. This is a comparison of dimensions and imposes no bound on the ambient space. The changes cost $O(q)$ and the three new spaces are independent. By the metric estimates at the start of the section, the old tests have costs $O(q)$ at these inputs.

Intersect each graph variable with its pair sum. Discard a complementarily split vertical kernel inside the relation, of dimension $O(q)$ by the target test. The remaining relation is a graph on its projection to the source. That projection has codimension $O(q)$ in the source by the spanning test. Extend on the missing part by a zero map. For an identifying relation the kernel of the resulting map is also $O(q)$ by disjointness from the source axis. Replace its action on that kernel by an isomorphism onto a complement of the range. This yields exact identifying isomorphisms.

All changes of relations have distance $O(q)$. Every term now evaluates on graphs in genuine common coordinates. The intersection of the graphs of two maps on $W$ has dimension $\dim\ker(A-B)$, so the rank of their difference is half the graph distance. All required word equations hold to rank $O(q)$.

Repair $E$ to an idempotent. The equations $EF=FE=0$ to this accuracy imply that $F$ differs by rank $O(q)$ from its compression to $\im(I-E)$. There it is approximately idempotent and has rank within $O(q)$ of the full dimension by the rank sum test. Lemma~\ref{lem:calc} and the complement rank formula give $F\simeq I-E$ with error scale $q$. The image dimensions of all fixed word terms changed by $O(q)$ as well. The numerical alternative of Theorem~\ref{th:chain} proves the claimed estimate.

For vanishing relative cost, $w/w'$ tends to $1/3$. The untouched arrangement labels normalized by $w$ satisfy the required dimension equations in the limit. Pass to a subsequence and use Theorem~\ref{th:chen}. Conversely use Lemma~\ref{lem:links}, exact graph maps for the chains and actual independent slots. The rank links and the arrangement equations have total cost $o(w)$, which suffices.
\end{proof}

\section{Compressing tests into a flag}

We prove a general construction for any finite tests of the three kinds just used. Let $W'$ be the span of the raw variables and $w'=\dim W'$. All their terms are contained in this span. Let $O_1,\ldots,O_a$ be the chosen output terms. In the application $a=d+2$.

\subsection{Independent copies for numerical comparisons}

For each occurrence of a summand in a dimension inequality, after clearing denominators and putting the two sides in nonnegative form, reserve a separate copy of $W'$. Reserve one extra copy for each output. Include $W'$ itself among these slots, for a total of $b'$ spaces $D_1=W',D_2,\ldots,D_{b'}$. Write $V=\sum D_i$ and $v=\dim V$. The new copy spaces are free input variables. Require each independent of the preceding sum. In $D_1+D_j$ take an identifying relation $R_j$, using a fresh variable intersected with this pair sum. Require it to complement each axis there. Replace a term $A\subseteq W'$ in its assigned slot by
\[
                      A^{(j)}=D_j\cap(R_j+A).
\]
With exact links this is its isomorphic copy.

For each numerical comparison let $P,Q$ be the sums of copies assigned to its two sides. They use disjoint lists of slots. Require, with a fresh variable intersected with $P+Q$ giving $R$,
\[
          R\cap P=R\cap Q=0,\qquad P\subseteq Q+R.
\]
If the left side is empty omit the test. For an empty right side require the left side to vanish by disjointness from itself.

\begin{lemma}\label{lem:slots}
Let $\rho$ be the sum of all costs of the resulting containment and disjointness tests, including the original tests of these two kinds. Then $v=b'w'+O(\rho)$, each copied dimension differs from the original by $O(\rho)$, and the original total cost $q$ is $O(\rho)$. Conversely one can extend any raw assignment using exact slots, with $\rho\le q$ when the same cleared inequalities are used.
\end{lemma}
\begin{proof}
The comparison of pair spans with the two axis complements gives all slot dimensions $w'+O(\rho)$ as in Proposition~\ref{prop:subspace-errors}. Independence in order gives the sum estimate and the analogous estimate for any sublist of subspaces taken in separate slots.

For a copy term, $R_j+A$ has dimension $\dim R_j+\dim A+O(\rho)$ by the source disjointness test. Adding $D_j$ gives dimension $\dim R_j+\dim D_j+O(\rho)$ by the target complement tests. Subtracting dimensions proves the copy estimate. In a comparison $P\subseteq Q+R$ up to cost $\rho$, one has
\[
 \dim P-\dim(P\cap Q)\le\dim R+O(\rho),
 \qquad
 \dim R+\dim P\le\dim(P+Q)+O(\rho).
\]
The second estimate uses the intersection with $P$ and containment of $R$ in $P+Q$. Since $\dim(P\cap Q)=O(\rho)$, the desired inequality follows to $O(\rho)$. Summing a fixed number proves the bound on $q$.

For the extension take actual independent copies and identifying graphs. On a subspace of $P$ of dimension $\min(\dim P,\dim Q)$ take the graph of an injection into $Q$. This graph is disjoint from both axes. The missed dimension in $P\subseteq Q+R$ is exactly the positive part of $\dim P-\dim Q$. This proves the converse.
\end{proof}

\subsection{Turning failure costs into one nested list}

Every term in the resulting tests is contained in $V$ on arbitrary assignments. The fresh variables for links and comparisons were intersected with their allowed sums precisely to ensure this. For each containment $A\subseteq B$ take a fresh variable intersected with $V$, denoted $C$. Add the two terms
\[
                   (A+B)\cap C,\qquad B+C
\]
to lists called the lower and upper lists, respectively. Put every tested intersection directly on the lower list. The containment cost is bounded by the sum of the lower dimension and the upper codimension in $V$. Indeed
\begin{align*}
 \dim((A+B)\cap C)+v-\dim(B+C)
 &=\dim(A+B)-\dim B\\
 &\quad+v-\dim(A+B+C)\\
 &\quad+\dim(B\cap C).
\end{align*}
Choosing $C$ complementary to $B$ in $V$ makes the upper term full and realizes exactly the containment cost.

Let $L$ be the sum of the lower terms and $H_0$ the intersection of the upper terms, using $V$ when the upper list is empty. An empty lower list can use a fresh variable intersected with $V$ and chosen zero in extensions. Let $S_i$ denote the sum of the first $i$ output copies. Put
\[
       G_0=L+H_0,\qquad F_i=L+(H_0\cap S_i).
\]
This gives $L\subseteq F_1\subseteq\cdots\subseteq F_a\subseteq G_0\subseteq V$ on every input. Define
\[
                 \sigma=\dim L+v-\dim G_0 .
\]
Every lower term has dimension at most $\dim L$, and $\dim H_0\ge\dim G_0-\dim L$. Hence every upper codimension is at most $\sigma$, giving $\rho=O(\sigma)$. Also
\[
                 \dim F_i=\sum_{j\le i}\dim O_j+O(\sigma)
\]
by Lemma~\ref{lem:slots} and the two bounds on $L,H_0$. Conversely choosing the specified complements gives $H_0=V$ and $\sigma\le\rho$.

\subsection{Saving an observation}

Introduce free spaces $Y_0,Z_0$ and the term transformation
\[
                   \Psi(S)=V+(Y_0\cap(S+Z_0)).
\]
Use the flag
\[
      A=\Psi(L),\quad B_i=\Psi(F_i),\quad D=\Psi(G_0).
\]
Write $\alpha=\dim A$, $\beta_i=\dim B_i$, $\gamma=\dim D$, and $\beta_0=\alpha$. Each operation preserves containment and cannot increase the dimension difference of nested arguments. Thus
\[
        \gamma-\alpha\le\dim G_0-\dim L\le v\le\alpha .
\]
The nonnegative losses add to $\Delta=2\alpha-\gamma$. In particular
\[
 \sigma\le\Delta,\qquad
 0\le\alpha-v\le\Delta,\qquad
 0\le\dim F_i-\dim L-(\beta_i-\alpha)\le\Delta .
\]
The last estimate follows by splitting the first loss at $F_i$. Consequently
\begin{align}
 \gamma&=2b'w'+O(\Delta),\label{eq:flag1}\\
 \beta_i-\beta_{i-1}&=\dim O_i+O(\Delta).\label{eq:flag2}
\end{align}

Conversely embed the assignment in a larger space, take $Y_0$ a disjoint isomorphic copy of $V$ and take $Z_0$ the graph of an isomorphism between $V$ and $Y_0$. Then $Y_0\cap(S+Z_0)$ is a copy of $S$ for $S\subseteq V$, so $\dim\Psi(S)=v+\dim S$. This realizes $\Delta=\sigma$ and the required increments in the limit. There is no need to observe $\dim V$ in the transformed flag.

\section{Five inputs and the full normalized region}

The construction so far uses many free subspaces. We first show why only five are needed, then recover the desired faces on the full region.

\begin{lemma}[Cyclic substitution]\label{lem:cyclic}
Given any list of terms in $N$ subspace variables, there is a list of terms in five variables with exactly the same simultaneous dimension profiles over each field, even before taking a cone or closure.
\end{lemma}
\begin{proof}
It suffices to produce terms returning any given $N$ subspaces in a common isomorphic copy of their ambient space. On arbitrary inputs the returned terms are simply some assignment, so the reverse inclusion will then be automatic.

Set $a=N+1$, $m=2a+1$ for this proof only. Take $X,Y$ independent, each the direct sum of $m$ copies of the raw ambient space indexed by $\Z/m\Z$. Denote these copies by $X_i,Y_i$. Let $B$ be the sum of all difference links from $X_i$ to $Y_{i+1}$ and $C$ the corresponding sum from $X_i$ to $Y_i$. A difference link consists of the vectors $x-y$ corresponding to the same coordinate vector. Let the fifth space $A$ be the direct sum of full copies at $X_0,X_a$, the prescribed subspaces at $X_1,\ldots,X_N$, and zeros elsewhere.

The term
\[
                \mathcal T(D)=X\cap(C+(Y\cap(B+D)))
\]
moves subspaces of $X$ forward one place. Indeed $Y\cap(B+D)$ transports $D$ along the shifted identification, after which the outer operation transports it back by the unshifted one. The supports $[0,a]$ and $[a,2a]$ meet only at $a$ on the indicated cycle. Hence
\[
                          A\cap\mathcal T^a(A)=X_a.
\]
Its successive shifts yield each $X_i$. Apply $\mathcal T^{m-i}$ to $X_i\cap A$ to obtain the original $i$th subspace in $X_0$ for $1\le i\le N$. Substitution in the given terms proves the lemma.
\end{proof}

\subsection{Normalization and the penalty}

Apply the compression to Proposition~\ref{prop:subspace-errors} and then Lemma~\ref{lem:cyclic}. The containment chain survives the substitution, since every returned list is a legitimate raw assignment. In particular $\Delta\ge0$ on the cone. Write $u=\beta_1-\alpha$, $v_2=\beta_2-\beta_1$ in this section. By \eqref{eq:flag1}, \eqref{eq:flag2} and $w'=3w+O(q)$,
\[
        \gamma=6b'w+O(\Delta),\qquad
        6b'L_n(u,v_2)\le c_n\gamma+C_3\Delta
\]
for one constant $C_3$. This homogeneous inequality holds on the closed cone. To identify its equality cases when $\Delta=0$, observe that every normalized point is a limit of individual normalized assignments. Indeed direct sums respect both sum and intersection of terms in their respective summands. The proof of Lemma~\ref{lem:normalize} applies verbatim, ignoring all profiles with final dimension zero, which vanish since the terms form a flag.

On the section $\gamma=1$, at $\Delta=0$ the first coordinate is $1/2$. Along normalized approximations $\Delta/\gamma\to0$ in raw dimensions, whence $w/\gamma\to1/(6b')$. The remaining increments are
\[
              \frac{z_i}{6b'}\qquad(1\le i\le d+2)
\]
for some $z\in K$ by Proposition~\ref{prop:subspace-errors}. Conversely each $z$ in a generating component has a lift, using the extensions in Lemma~\ref{lem:slots}, the choices of complements and the disjoint copy of $V$ in the last transformation. In those extensions $\Delta/\gamma\to0$. The dimensions of the outputs determine the entire observed profile on that section.

Choose any integer $M>C_3$. On the full normalization maximize
\[
                   6b'(pu-v_2)-M(2\alpha-\gamma).
\]
For $p\in I_m$ the upper bound is $s_m(p)-(M-C_3)\Delta$. Every $z\in A_m$ realizes the first term with zero defect. Thus if $P_m$ is nonempty convex, the optimizing points have $\Delta=0$ and their output vectors are precisely $A_m$ by Lemma~\ref{lem:effective}. The inverse takes the last $d$ increments among the $\beta_i$ and multiplies by $6b'/x_m$. The number of observations is $(d+2)+2$, proving Theorem~\ref{main:flag}.

\section{Consequences for optima and finite codes}

\subsection{The value can be much simpler than the face}

In both hosts the support value at a promised nonempty index is rational at any rational parameter in its interval. In the graph it is
\[
                       \frac{MS+s_m(p)}{M-b},
\]
and in the flag it is $s_m(p)$. In particular neither value requires computing a point of $P_m$. This is useful when interpreting the comparison theorem. The difficulty can lie entirely in the geometry of equality.

\begin{corollary}\label{cor:irr}
There is an open price interval on a fixed graph on which the unique optimal rate vector is independent of the price and has an irrational coordinate. At each rational price in that interval the optimal value is rational and no finite code attains it, over any field of characteristic different from two.
\end{corollary}
\begin{proof}
Take $P_m$ to be the singleton with first coordinate $1/\sqrt2$ and other coordinates zero. Its complement is effectively open by rational approximation of the square root. Theorem~\ref{main:graph} gives the unique optimizer. One designated rate is $x_m/(b\sqrt2)$. Every finite code has rational rates. The displayed formula gives the value.
\end{proof}

The same argument applies to an optimal segment with one fixed irrational coordinate. For example in dimension two use $\{1/\sqrt2\}\times[0,1]$. Then there are continuum many optimal points, all of them unattainable. On the flag side every individual dimension assignment normalized by the last dimension is rational, giving the analogous statements.

For a field-dependent question one should distinguish this assertion from variation of finite attainable lengths within a rational optimum. In Corollary~\ref{cor:irr} no finite length works, and the same irrational coordinate excludes all fields simultaneously. The symmetric broadcast rate of the very same graph is attained over all fields by the explicit independent-set code.

\subsection{Exact support tests without a nonemptiness promise}

Take the rational midpoint $p_m$ of $I_m$. For any deletion program, including one with nonconvex survivor set, the upper target is attained precisely when $P_m$ is nonempty. Indeed a surviving point gives a lift, and attaining the target forces zero penalty and a point of $\conv A_m$. The latter is empty if there are no survivors. If the target fails, compactness gives a strict gap, although there need not be a computable lower bound on that gap.

\begin{corollary}
For the computable sequence of rational prices and corresponding rational targets just described, equality of the optimal value to the target is $\Pi^0_1$-complete on the indices of the sequence. This holds for either host, with the respective field conventions.
\end{corollary}
\begin{proof}
Emptiness is semidecidable by waiting for a finite cover of the cube by deleted boxes. Such a cover exists if the survivors are empty by compactness, and the finite check uses rational inequalities. Conversely, delete the whole cube if a given program halts, and delete nothing otherwise. Equality then holds exactly for nonhalting. This is a many-one reduction of the standard complete problem~\cite{Rogers}.
\end{proof}

A different test has a higher complexity even when the upper target is always attained. We give it next before passing to the comparison of entire orders.

\subsection{A fixed instance with a countability test}

Assume $d\ge2$. Write $2^{\N}$ for Cantor space and $\N^{\N}$ for Baire space with their product topologies. A recursive tree $T$ on the natural numbers is a decidable, prefix-closed set of finite sequences, and a branch is an infinite sequence all of whose finite prefixes belong to it. We may use a uniform enumeration of primitive recursive trees, closing downwards by requiring the listed property at every prefix. Well-foundedness in this enumeration is $\Pi^1_1$-complete~\cite{Sacks,Moschovakis}. To recall the normal form, an analytic predicate with an existential real and an arithmetic matrix can include in its witness functions giving the existential number choices for preceding universal choices. Check all finite obligations in stages, deferring a test that needs more oracle bits or time. Reject a node only on a detected violation. This gives a primitive recursive prefix test and a branch precisely when the original existential predicate holds.

For $T$ use binary strings parsed in successive blocks
\[
                       1^{a_0}0 b_0\,1^{a_1}0 b_1\cdots ,
 \qquad a_i\in\N,\quad b_i\in\{0,1\}.
\]
Require the sequence of $a_i$ in every completed list of blocks to belong to $T$, allowing the empty list regardless of $T$. The binary sequences with no detected violation form an effectively closed set $C_T$. They include the infinite string of ones. If there is no branch, every such sequence has only finitely many completed blocks, so it is eventually all ones and there are at most countably many possibilities. If there is a branch, its freely chosen $b_i$ give continuum many possibilities.

Map $C_T$ by the ternary Cantor embedding into $[0,1]$, using digits zero and two, and take the convex hull of the corresponding $(t,t^2)$, with zero extra coordinates. This compact convex set is uniformly co-c.e.\ closed. For instance, retain the permitted cylinders at finite stages and bound the corresponding arcs by rational rectangles of diameters tending uniformly to zero, nested under refinement. Convex hulls of the finite unions decrease to the desired set by the compactness argument of Lemma~\ref{lem:effective}. Each generating point is exposed by $2t x-y$, with the parameter $t$ fixed for that point. Every extreme point belongs to the generating set by finite convex representation.

\begin{proposition}
For the resulting computable sequence of rational prices, both of the following tests are $\Pi^1_1$-complete.
\begin{enumerate}
\item The optimizing face has at most countably many extreme points.
\item Every extreme point of the optimizing face has rational coordinates.
\end{enumerate}
\end{proposition}
\begin{proof}
If the tree is well founded, every coding real has an eventually constant ternary expansion and is rational. If there is a branch, the continuum of extreme points cannot be contained in the countable set of rational vectors. Rational affine identifications with rational affine inverses preserve both properties. Thus on this sequence each test agrees exactly with well-foundedness, giving the upper and lower bounds on the stated domain.
\end{proof}

These examples separate information in the support value, the individual points and the extreme points. The next construction uses incidences among proper faces, which survive arbitrary abstract order isomorphisms.

\section{Prescribing the ordinary edges of a convex body}

We supply a geometric realization for the last theorem. A face of a convex set is a convex subset containing both endpoints of any segment in the set whose relative interior it meets. A supporting hyperplane cuts out an exposed face. We regard singleton extreme points as atoms of the face order. Background on these notions can be found in Rockafellar~\cite{Rock} and Schneider~\cite{Schneider}. The use of a polynomial on the moment curve is related to the neighborliness argument for cyclic polytopes~\cite{Ziegler}. Here we must also exclude every unwanted ordinary edge.

Let $X\subset[0,1/4]$ be nonempty compact. Prescribe a family $\mathcal S$ of singletons and unordered pairs in $X$ which contains all singletons and is closed in the Hausdorff metric. Equivalently take a compact symmetric subset $D$ of $X^2$ containing the diagonal. An ordered pair on the diagonal represents a singleton. Call the two-element sets the edges of the marked graph.

\begin{theorem}\label{th:geometry}
There is a convex body $B$ in $\R^4$ with a copy of $X$ on its extreme points such that the only nonsingleton nonempty proper faces are precisely the prescribed segments. Every nonempty proper face is exposed. There are continuum many other extreme points and they are incident with no segment face. If $D$ is given by finite rational approximations to arbitrary Hausdorff precision, the body has a uniform negative description.
\end{theorem}
\begin{proof}
Use $v(s)=(s,s^2,s^3,s^4)$ on $[0,1]$. Take a rational Lipschitz constant $L\ge1$, for instance $L=6$ by the Euclidean norm bound for the derivative. For $a=(a_1,a_2)\in D$ let $A_a$ be the closed segment between $v(a_1)$ and $v(a_2)$, possibly a point. Let $p_a$ be the affine functional defined by
\[
                  p_a(v(s))=-(s-a_1)^2(s-a_2)^2.
\]
Such a functional exists by expansion and is unique by independence of the five monomials of degrees zero through four.

On the closed unit ball let $t(x)=2-\|x\|^2$. Choose a rational $\lambda>0$ with $\lambda L^4<1$. Define $B$ inside that ball by
\begin{equation}\label{eq:convex}
        F_a(x):=p_a(x)+\lambda\frac{\dd(x,A_a)^4}{t(x)^3}
               \le0 \quad(a\in D).
\end{equation}
We check the convexity and the equality case carefully. For $r\ge0$ and $t>0$ the function $f(r,t)=t(r/t)^4$ is convex, as follows from Jensen's inequality for the fourth power with weights proportional to the weighted denominators. It increases with $r$ and decreases with $t$, strictly in $t$ when $r>0$. This is the perspective construction of convex analysis~\cite{BV}. Distance to a convex set is convex by taking convex combinations of nearest points. The function $t(x)$ is strictly concave. Therefore $F_a$ is convex. Moreover its midpoint inequality is strict at distinct points if at least one lies outside $A_a$. Indeed the mean distance is then positive, and replacing the mean denominator variable by the larger midpoint value strictly decreases $f$ at that distance. The distance inequality and convexity of $f$ give the remaining weak inequalities.

The curve portion inside the ball is feasible. At a curve point let $\rho=\min_i |s-a_i|$. Then $-p_a(v(s))\ge\rho^4$ and the distance is at most $L\rho$. The denominator is at least one. This gives strictness when $\rho>0$. In particular the entire marked curve lies inside the ball and is feasible. The convex hull of five distinct samples from $[0,1/4]$ has nonempty interior by the Vandermonde determinant. Each $A_a$ belongs to $B$ by convexity. The inequality $p_a\le0$ holds there with equality exactly on $A_a$, since the penalty vanishes precisely there. This exposes the specified faces.

Let $F$ be any nonempty proper face, and take $x$ in its relative interior. It is on the boundary of $B$. At least one constraint is active, possibly the ball, by compactness of $D$ and joint continuity. An active ball forces a singleton by strict convexity. Otherwise fix an active $a$. Given $y\ne x$ in $F$, extend the segment from $y$ beyond $x$ in $F$. The convex function $F_a$ is nonpositive along this whole segment and attains zero at an interior point, hence is identically zero there. The strict midpoint property puts both endpoints in $A_a$. Thus $F\subseteq A_a$ for any nonsingleton $F$. It is a face of that segment and must be the whole segment.

It remains to show exposure of extreme points outside the marked copy. Such a point belongs to no $A_a$, since interior points of a nontrivial segment are not extreme. At an active ball the tangent plane suffices. Otherwise at an active $a$ the point lies in the interior of the ball and on the boundary of the individual sublevel body of $F_a$. Indeed a curve point distinct from the two roots gives strict inequality. Extending the segment from that strict point slightly beyond an alleged interior zero contradicts convexity. Take a supporting plane to this individual body. If there were a second point of contact in $B$, the midpoint would lie in the interior of the ball and satisfy $F_a<0$ by strictness. This is impossible on a supporting plane.

The curve crosses the unit sphere at some $s_0\in(1/4,1)$. At $v(s_0)$ the inequalities in \eqref{eq:convex} are uniformly strict by compactness. A relatively open patch of the sphere therefore survives, giving continuum many additional points exposed by their tangent planes.

Finally, a maximum over $D$ of the constraints in \eqref{eq:convex} is computable on a compact neighborhood of the ball where $t$ stays positive. To see this directly, distance to a segment is a minimum over the unit interval of coefficients. Both this minimization and maximization over $D$ admit finite-net approximations with computable error by the displayed formulas and a positive lower bound on the denominator. A rational closed box on which this maximum is strictly positive can be certified by increasingly fine nets and continuity bounds. Boxes disjoint from the unit ball are also enumerable. These open interiors cover the complement of $B$, giving the asserted negative description. These are ordinary compact-set representations in computable analysis~\cite{Weihrauch}.
\end{proof}

\begin{corollary}\label{cor:graphs}
For two such marked graphs with no isolated vertices, the resulting bodies have isomorphic abstract face orders if and only if the marked graphs are isomorphic.
\end{corollary}
\begin{proof}
The atoms are the extreme points. Two distinct atoms have a common proper upper bound precisely when they are endpoints of one of the listed segments. The nonisolated vertices therefore recover the marked graph. Conversely extend a marked graph isomorphism by a bijection of the two sets of additional isolated points. The endpoints determine every segment face, leaving only the top and bottom elements to assign.
\end{proof}

The ambient dimension here is best possible for prescribing arbitrary finite graphs as the full list of nonsingleton proper faces on the marked vertices. In dimension at most three, five points have an affine dependence. Its positive and negative parts give two disjoint nonempty sets of points with intersecting convex hulls. The smaller set has at most two points. If all five were extreme and every pair spanned a face, that smaller hull would be a face. It would then contain the other points in the dependence, contrary to extremality. This observation concerns arbitrary prescriptions, without claiming a minimum dimension for every logical application.

\section{Truth as a comparison of two optimal face orders}

We prove Theorem~\ref{main:logic}. We use standard classical set theory with choice. The isomorphisms in this argument need not be given by algorithms. The maps producing the input prices must be effective.

\subsection{Two types for each quantifier suffix}

Write $C=2^\N$. Put an input sentence into prenex form, with quantifiers over $\N$ or over $C$. Each set is represented by its characteristic sequence. We may expand equality of sets by extensionality before taking prenex form. After all number arguments have been fixed the matrix uses finitely many queried bits and has an effective clopen truth set on the remaining real arguments. There is no bound on the number of bits uniform in the numerical arguments.

Associate to each assignment of a prefix of the quantified variables a rooted colored tree evaluating the remaining formula. We also build two canonical trees, called true and false, for each suffix. We use colors for structural levels and two different colors for terminal truth values. No choice of value of a quantified variable will appear as a color.

At an empty suffix use a single vertex of the appropriate truth color. Suppose the two types for a shorter suffix have already been built. At an existential quantifier attach to a new root one child tree for each possible witness, repeated with multiplicity continuum using a free Cantor coordinate. Add continuum many copies of the canonical false tree for the shorter suffix. In the canonical false case for the new suffix use just continuum many false children. In the canonical true case use continuum many children of each type. At a universal quantifier add continuum many true children instead, interchanging the roles of the two types. Every copy has its own vertices.

\begin{lemma}\label{lem:truth}
For each suffix the two canonical rooted colored trees are nonisomorphic. The evaluation tree is isomorphic to the canonical tree for the truth value of the suffix at its assigned prefix.
\end{lemma}
\begin{proof}
The terminal case holds by the colors. At an existential quantifier the child type for true occurs exactly when there is a successful witness. Its multiplicity when present is continuum, since the set of witnesses has size at most continuum and each contributes continuum many copies. The multiplicity of false is always continuum. Thus the two multisets of rooted types differ in the canonical cases. Equality of multisets gives an isomorphism by matching copies and choosing the isomorphisms within them. Universal quantifiers give the same argument with truth values exchanged.
\end{proof}

Using just a canonical true tree for each sentence would give a varying comparison target. The next step makes one target work for the entire sequence.

\subsection{A fixed graph for all comparisons}

Enumerate prenex sentences by indices $j\in\N$ with a computable index for the syntactic conversion above. Take the disjoint union of a component for each $j$. In component $j$ put a root with its own distinct color and attach one canonical true tree for its sentence by a single edge. Use colors for those roots disjoint from all evaluation colors. This is the reference graph. For the graph indexed by $i$ change only the attached tree in component $i$ to the evaluation tree of sentence $i$.

Replace every color by a distinct even positive number of private leaves, at least two, and forget colors. The added leaves are exactly the vertices of degree one. Indeed each old vertex has at least two private neighbors. Counting leaf neighbors therefore recovers all colors. An isomorphism must match each component root to the root of the same index, so must match the attached trees as rooted trees. Conversely an isomorphism of the attached trees at $i$ extends by the unchanged components and arbitrary matching of the leaf sets. By Lemma~\ref{lem:truth} the result is isomorphic to the reference graph exactly for true sentences.

\subsection{Compact incidence}

To use Theorem~\ref{th:geometry} we must make the edge data compact with effective finite nets. The apparent difficulty is that a quantifier over natural numbers makes the vertices a union of countably many spaces. Direct compactification could introduce edges changing the truth test. We describe the labels and the added edges explicitly.

Use one block for each finite discrete address. This address specifies the component, all preceding choices of number variables, choices of evaluation or padding branches and canonical child types when appropriate, and the leaf number for a private leaf. A terminal color is a discrete case, tested by the matrix at the indicated number arguments. The remaining coordinates along a path are the set witnesses and independent repetition indices in $C$. Each block is therefore a finite Cantor product restricted by an effectively clopen condition, or a singleton, or empty. Emptiness of the clopen restriction is decidable by finitely many bit tests. In particular we never test a quantified formula when determining whether a block exists.

Enumerate these possible addresses by natural numbers, allowing empty blocks for invalid addresses. A child projects to a fixed parent block by dropping the final instructions and their new real coordinates. The graph of this map is compact with computable finite nets, since the clopen restriction uses finitely many bits and the maps are projections. For a private leaf the parent has the same free real coordinates.

Embed the block numbered $r$ into the Cantor cylinder $1^r0$ by interleaving its coordinate bits, using the constant zero continuation for a singleton. Add the point $h=1^\infty$. Join $h$ to every other vertex. It is the unique universal vertex, since each preceding vertex misses vertices of other components. Thus deletion of $h$ recovers exactly the preceding isomorphism problem. Now embed the whole space into $[0,1/4]$ by scaled ternary Cantor digits.

The diagonal and the ordered edge pairs are compact. Any limiting pair with both endpoints away from $h$ eventually belongs to fixed blocks and satisfies the closed incidence test there. Every other possible limit is already a star edge or the singleton at $h$. For a uniform finite net discard sufficiently late blocks, moving discarded vertices to $h$. A pair with one discarded endpoint now gives a valid pair to $h$, and with both discarded gives the diagonal point. The cost tends to zero uniformly because the cylinders of the discarded blocks begin with a long common run of ones. On the finitely many retained blocks the finite clopen tests and projection descriptions give nets to any requested accuracy. This construction is independent of the truth of the input sentence.

\subsection{Conclusion of the comparison proof}

Apply Theorem~\ref{th:geometry} to the reference graph and each comparison graph. They have no isolated vertices. Corollary~\ref{cor:graphs} therefore equates comparison of the face orders with truth of the input. The bodies are contained in the unit ball and the rational affine map $x\mapsto (x+\mathbf1)/2$ puts them into the four-cube. Their complements have uniform enumerations by the final paragraph of Theorem~\ref{th:geometry}. Obtain an index by writing the relevant sentence number into the program, and use the rational midpoint of its price interval. Do the same once for the reference graph. Theorems~\ref{main:graph} and~\ref{main:flag} preserve the whole abstract face order because their maps are affine isomorphisms. They also preserve exposure relative to the optimizing bodies. This proves Theorem~\ref{main:logic}.

For example the comparison includes the truth problem for every finite level of the effective analytical hierarchy. At a given level one can fix a formula for a universal predicate, substitute the integer argument and then use the price map. An upper bound at that same level for all such comparisons would contradict diagonalization using the complementary universal predicate at the next level. We make no claim that isomorphism between arbitrary optimal faces has a description in second-order arithmetic. The isomorphisms can act on continuum many atoms and are not required to admit real codes.

\section{Scope of the constructions}

The graph and subspace realizations share the same two coordinates for selecting an index. The first records the dimension of a longest chain and the second its terminal kernel. In both proofs the accumulation of supporting lines is harmless because summing the rank comparisons through depth $n$ incurs error of order $n^2$, exactly the order of the coefficient divided out of the inequality. A pointwise error estimate for each fixed depth would give no common choice of the large price coefficient.

Several restrictions have different sources. The characteristic restriction in the graph proof enters when sign assignments are read using binary projections and when two copies of a word sum are used. The geometry of the triangular chains makes no such reference to the field. The five-variable proof uses graphs of linear maps and tests on dimensions instead, so survives in characteristic two. Whether a graph with the full price conclusion can work uniformly also in characteristic two is left open here.

The data supplied by a negative description can be arbitrarily slow to restrict the feasible set. Only points above the two selected ranks require lifts, and their auxiliary coordinates are forced at equality. We obtain no uniform procedure to recover a maximizing point from a negative description, nor do we infer a finite block length at which a prescribed face becomes exact. These are distinct questions even when the optimal objective value is given explicitly.

Finally, the comparison of orders is intrinsic to the optimizing face. It does not ask for an automorphism of the surrounding coding region. The distinction is essential when artificial coordinates are present. The argument works because every coordinate used to enforce the comparison has a prescribed affine value at equality.

\end{document}